\documentclass[11pt,reqno]{amsart}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb,mathtools}
\usepackage{microtype}

\usepackage[
  a4paper,
  top=27mm,
  bottom=29mm,
  left=25mm,
  right=25mm,
  headheight=16pt,
  headsep=7.5mm,
  footskip=11mm,
]{geometry}

\usepackage{xcolor}
\usepackage{booktabs}
\usepackage{array,tabularx}
\usepackage{fancyhdr}
\usepackage{needspace}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage[
  font=footnotesize,
  labelfont=bf,
  labelsep=period,
  skip=7pt,
]{caption}
\usepackage[
  unicode=true,
  bookmarks=true,
  bookmarksopen=true,
  bookmarksnumbered=true,
  colorlinks=true,
]{hyperref}

\definecolor{linknavy}{HTML}{142E54}
\definecolor{subgray}{HTML}{3C424A}
\definecolor{paulired}{HTML}{A6362A}
\definecolor{paulibloom}{HTML}{F7E5E1}
\definecolor{spiralteal}{HTML}{0E6B5E}
\definecolor{spiralfill}{HTML}{E3F3EF}
\definecolor{certamber}{HTML}{9E5A0E}
\definecolor{certfill}{HTML}{FAF0DB}
\definecolor{slatefill}{HTML}{EEF2F6}
\definecolor{holeblue}{HTML}{1B4F8A}

\newcommand{\papertitle}{Macroscopic Spin Reduction from Two Holes\\[0.14em]
  in the Infinite-\(U\) Hubbard Model on the Square Torus}
\newcommand{\pdfpapertitle}{Macroscopic Spin Reduction from Two Holes in the Infinite-U Hubbard Model on the Square Torus}
\newcommand{\paperauthor}{Kou Misaki}
\newcommand{\affiliation}{Sakana AI, Japan}
\newcommand{\draftdate}{December 23, 2026}

\hypersetup{
  linkcolor  = linknavy,
  citecolor  = linknavy,
  urlcolor   = linknavy,
  pdftitle   = {\pdfpapertitle},
  pdfsubject = {Volume-scale total-spin reduction in every ground multiplet of the two-hole infinite-U Hubbard model on the square torus},
  pdfauthor  = {\paperauthor},
}

\fancypagestyle{paperfirst}{%
  \fancyhf{}%
  \fancyfoot[C]{\footnotesize\thepage}%
}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}%
  \z@{1.25\linespacing\@plus0.35\linespacing}{0.55\linespacing}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  \z@{0.90\linespacing\@plus0.25\linespacing}{0.38\linespacing}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}%
  \z@{0.55\linespacing\@plus0.15\linespacing}{-0.65em}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\@secnumfont}{\bfseries}
\def\@seccntformat#1{\csname the#1\endcsname.\hspace{0.55em}}
\renewcommand{\tocsection}[3]{%
  \indentlabel{\@ifnotempty{#2}{\makebox[2.1em][l]{#2.}}}#3}

\def\l@section{\@tocline{1}{0.2pt}{0pt}{0pt}{\footnotesize\linespread{1.02}\selectfont}}
\def\@starttoc#1#2{\begingroup
  \setTrue{#1}%
  \par\addvspace{0.55\baselineskip}%
  \noindent{\normalfont\normalsize\bfseries #2}\par\nopagebreak\vspace{0.22\baselineskip}%
  \makeatletter
  \@input{\jobname.#1}%
  \if@filesw
    \@xp\newwrite\csname tf@#1\endcsname
    \immediate\@xp\openout\csname tf@#1\endcsname \jobname.#1\relax
  \fi
  \global\@nobreakfalse \endgroup
  \addvspace{0.45\baselineskip}%
  \let\tableofcontents\relax
}
\makeatother
\AddToHook{cmd/section/before}{\par\Needspace{8\baselineskip}}

\numberwithin{equation}{section}
\newtheoremstyle{nagaokathm}
  {8pt plus 2pt minus 1.5pt}
  {8pt plus 2pt minus 1.5pt}
  {\itshape}
  {0pt}
  {\bfseries}
  {.}
  {0.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont(#3)}}

\newtheoremstyle{nagaokarem}
  {6pt plus 2pt minus 1.5pt}
  {6pt plus 2pt minus 1.5pt}
  {\normalfont}
  {0pt}
  {\bfseries}
  {.}
  {0.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont(#3)}}

\theoremstyle{nagaokathm}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{nagaokarem}
\newtheorem{remark}[theorem]{Remark}

\AddToHook{env/theorem/before}{\par\Needspace{6\baselineskip}}
\AddToHook{env/proposition/before}{\par\Needspace{6\baselineskip}}
\AddToHook{env/lemma/before}{\par\Needspace{6\baselineskip}}

\renewenvironment{abstract}{%
  \par\vspace{0.8\baselineskip}%
  \begin{list}{}{%
    \setlength{\leftmargin}{9mm}%
    \setlength{\rightmargin}{9mm}%
    \setlength{\topsep}{0pt}%
    \setlength{\partopsep}{0pt}%
    \setlength{\parsep}{0pt}%
    \setlength{\itemsep}{0pt}%
    \setlength{\listparindent}{1.2em}%
  }%
  \item\relax
  \small\linespread{1.06}\selectfont
  \noindent{\bfseries Abstract.}\hspace{0.45em}\ignorespaces
}{%
  \end{list}%
  \par\vspace{0.75\baselineskip}%
}

\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Nat}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\1}{\mathbf 1}
\newcommand{\ii}{\mathrm i}
\newcommand{\ee}{\mathrm e}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\avg}{\operatorname{avg}}
\newcommand{\dev}{\operatorname{dev}}

\newcommand{\kin}{\mathcal K}
\newcommand{\Smax}{S_{\max}}
\newcommand{\wL}{w_L}
\newcommand{\cP}{\mathcal P}
\newcommand{\cB}{\mathcal B}
\newcommand{\cM}{\mathcal M}

\newcommand{\re}{\operatorname{Re}}
\newcommand{\code}[1]{\texttt{\detokenize{#1}}}
\begin{document}
\thispagestyle{paperfirst}
\pdfbookmark[1]{Title and abstract}{title}
\begin{center}
  {\bfseries\fontsize{14.4pt}{19.4pt}\selectfont\papertitle\par}
  \vspace{0.75\baselineskip}
  {\normalsize\scshape\paperauthor\par}
  \vspace{0.16\baselineskip}
  {\small\itshape\affiliation\par}
  \vspace{0.20\baselineskip}
  {\footnotesize\color{subgray}\draftdate\par}
\end{center}

\begin{abstract}
In the single-orbital infinite-\(U\) Hubbard model on a periodic \(L\times L\) square torus, removing a single electron from half filling produces a unique fully polarized Nagaoka ferromagnetic multiplet of total spin \(\Smax\). We prove that removing just \emph{two} electrons (\(N_e = L^2 - 2\)) instead reduces the total spin by a positive fraction of the system volume in \emph{every} ground multiplet, even though the total energy advantage over full spin polarization vanishes as \(O(L^{-2})\) (an energy-density difference of \(O(L^{-4})\)). Specifically, for nearest-neighbor electron hopping \(+1\) (unitarily equivalent on even-\(L\) bipartite tori to standard hopping \(-1\)) and zero magnetic flux, let \(E_0(L)\) be the ground-state energy, \(E(L; S)\) the minimum energy in the sector of total spin \(S\), and \(E_F(L) = E(L; \Smax)\) the ferromagnetic minimum at \(\Smax = (L^2 - 2)/2\). For every \(L \ge 4\), we show that \(E_F(L) = -8 + \wL\) with \(\wL = 4\sin^2(\pi/L)\), and that a planar spin-spiral trial state followed by a single orthogonal descent step strictly lowers the shifted kinetic energy to \(E_0(L) + 8 \le (1 - 1/128)\wL\), establishing the two-sided window \(1/(8L^2) \le E_F(L) - E_0(L) \le 64/L^2\). Because a variational gain of order \(L^{-2}\) cannot by itself distinguish a microscopic spin flip from a bulk loss of magnetization, we prove a complementary sharp finite-volume Pauli exclusion bound: for every \(\varepsilon > 0\) there exist \(\delta > 0\) and \(L_0\) such that every physical two-hole state with \(m \le \delta L^2\) down spins on any torus of side \(L \ge L_0\) still pays at least \((1 - \varepsilon)\wL\) in kinetic energy. Combining this exclusion estimate with an \(SU(2)\) highest-weight reduction yields universal constants \(c, c_1, c_2 > 0\) and \(L_0 \ge 4\) such that for every even \(L \ge L_0\), \(c_1/L^2 \le E_F(L) - E_0(L) \le c_2/L^2\) and every minimizing spin sector satisfies \(\Smax - S \ge c L^2\), uniformly across any accidental degeneracies (with conservative witnesses \(c = 10^{-120}\) and \(L_0 = 10^{50}\)). All ten theorems underlying this proof are verified from first principles in Lean~4.36.0.
\end{abstract}

\tableofcontents

\section{Introduction}\label{sec:intro}

In the infinite-\(U\) Hubbard model, the motion of a single hole can align all the electron spins, as Nagaoka showed for several lattices~\cite{Nagaoka1965,Nagaoka1966}. Thouless~\cite{Thouless1965} identified a related mechanism for vacancy motion in body-centered cubic solid \({}^3\mathrm{He}\). In Tasaki's formulation of the one-hole theorem~\cite{Tasaki1989}, nonnegative electron hopping and connectivity of the spin configurations at fixed \(S^z\) guarantee a unique ground multiplet of maximum total spin \(\Smax = N_e/2\). The periodic square lattice with the hopping convention used here satisfies these conditions~\cite{Bobrow2018}. Experiments have observed Nagaoka ferromagnetism in a quantum-dot plaquette~\cite{Dehollain2020} and imaged ferromagnetic polarons around particle dopants in a triangular optical lattice~\cite{Lebrat2024}.

Dou\c{c}ot and Wen~\cite{Doucot1989} showed that adding a second hole destabilizes the fully polarized state. For periodic boundary conditions, Fang, Ruckenstein, Dagotto, and Schmitt-Rink~\cite{Fang1989} found an energy below the ferromagnetic minimum \(E_F\) by solving the three-body problem of two holes and one reversed spin. S\"ut\H{o}~\cite[Theorem~2(iv)]{Suto1991} ruled out maximal-spin ground states on even square tori with two holes for all repulsions, including \(U = \infty\). At \(U = \infty\), T\'oth~\cite[Sections~3 and~4]{Toth1991} proved a one-spin-flip instability on a class of product graphs. On sufficiently large square tori this gives \(E(L;\Smax-1)<E_F(L)\).

For any fixed number of holes at \(U = \infty\), however, the \emph{total} energy difference \(E_F-E_0\) vanishes in the thermodynamic limit~\cite{Trugman1990,Tian1991JPA}. Tian~\cite{Tian1991PRB} also studied this energy criterion for a slowly growing number of holes. An energy comparison of this kind leaves the spin of the minimizing multiplets undetermined.

For two holes on the square torus the gain is only \(O(L^{-2})\), or \(O(L^{-4})\) per site. A one-spin-flip instability is compatible with a ground-state spin deficit \(o(L^2)\), which would leave the limiting spin density at its saturated value \(1/2\). \emph{For exactly two holes at \(U = \infty\) on large periodic \(L \times L\) square tori, must every ground multiplet satisfy \(\Smax - S \ge c L^2\), uniformly over all accidental ground-state degeneracies?}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,line cap=round,line join=round]
% =========================================================================
% PANEL (a): Physical setup on the L x L square torus (1 hole vs 2 holes)
% Box x in [0.05, 4.95], y in [4.75, 10.35]
% =========================================================================
\node[anchor=north west,font=\footnotesize\bfseries,text=linknavy,inner sep=0pt]
  at (0.05,10.72) {(a) Square torus (\(U=\infty\), \(N_e = L^2 - 2\))};

\begin{scope}
  \clip (0.05,4.75) rectangle (4.95,10.35);
  \fill[white] (0.05,4.75) rectangle (4.95,10.35);

  % Top comparison strip: 1 hole vs 2 holes
  \fill[slatefill] (0.17,9.28) rectangle (4.83,10.20);
  \draw[subgray!45,line width=0.5pt] (0.17,9.28) rectangle (4.83,10.20);
  \node[anchor=west,font=\fontsize{5.9pt}{7.3pt}\selectfont,align=left,text=subgray]
    at (0.25,9.74)
    {\textbf{1 hole} (Nagaoka): \(S = \Smax\) (full)\\
     \textbf{\textcolor{spiralteal}{2 holes (Thm.~\ref{thm:main})}}: \(\Smax - S \ge c L^2\)};

  % 4x4 periodic square lattice patch with 2 holes and spin background
  \pgfmathsetmacro{\gx}{1.28}
  \pgfmathsetmacro{\gy}{6.35}
  \pgfmathsetmacro{\gs}{0.82}

  % Subtle periodic boundary wrap stubs
  \foreach \k in {0,1,2,3} {
    \draw[subgray!35,densely dotted,line width=0.55pt]
      ({\gx-0.30},{\gy+\k*\gs}) -- ({\gx},{\gy+\k*\gs})
      ({\gx+3*\gs},{\gy+\k*\gs}) -- ({\gx+3*\gs+0.30},{\gy+\k*\gs})
      ({\gx+\k*\gs},{\gy-0.26}) -- ({\gx+\k*\gs},{\gy})
      ({\gx+\k*\gs},{\gy+3*\gs}) -- ({\gx+\k*\gs},{\gy+3*\gs+0.26});
  }
  % Interior lattice grid
  \foreach \k in {0,1,2,3} {
    \draw[subgray!55,line width=0.65pt]
      ({\gx},{\gy+\k*\gs}) -- ({\gx+3*\gs},{\gy+\k*\gs})
      ({\gx+\k*\gs},{\gy}) -- ({\gx+\k*\gs},{\gy+3*\gs});
  }

  % Draw spins at occupied sites (up = navy arrow, down = red arrow)
  \foreach \ix in {0,1,2,3} {
    \foreach \iy in {0,1,2,3} {
      \pgfmathsetmacro{\px}{\gx+\ix*\gs}
      \pgfmathsetmacro{\py}{\gy+\iy*\gs}
      \pgfmathtruncatemacro{\ishole}{(\ix==1 && \iy==1) || (\ix==2 && \iy==2)}
      \pgfmathtruncatemacro{\isdown}{(\ix==0 && \iy==2) || (\ix==3 && \iy==1) || (\ix==1 && \iy==3) || (\ix==2 && \iy==0)}
      \ifnum\ishole=1
        \fill[white] (\px,\py) circle (4.5pt);
        \draw[holeblue,line width=1.25pt] (\px,\py) circle (4.5pt);
      \else
        \ifnum\isdown=1
          \fill[paulibloom] (\px,\py) circle (4.0pt);
          \draw[paulired,line width=0.95pt,->] (\px,{\py+0.12}) -- (\px,{\py-0.14});
        \else
          \fill[slatefill] (\px,\py) circle (4.0pt);
          \draw[linknavy,line width=0.95pt,->] (\px,{\py-0.12}) -- (\px,{\py+0.14});
        \fi
      \fi
    }
  }

  % Hole coordinate labels x, y and hopping arc
  \node[font=\fontsize{6.3pt}{7pt}\selectfont\bfseries,text=holeblue,anchor=north west,inner sep=1pt]
    at ({\gx+1*\gs+0.11},{\gy+1*\gs-0.10}) {\(x\)};
  \node[font=\fontsize{6.3pt}{7pt}\selectfont\bfseries,text=holeblue,anchor=south west,inner sep=1pt]
    at ({\gx+2*\gs+0.11},{\gy+2*\gs+0.10}) {\(y\)};
  \draw[holeblue!85,->,line width=0.8pt]
    ({\gx+1*\gs+0.17},{\gy+1*\gs+0.05}) to[bend left=25] ({\gx+2*\gs-0.17},{\gy+1*\gs+0.05});

  % Bottom spiral-texture micro-bar
  \fill[spiralfill] (0.17,4.88) rectangle (4.83,5.84);
  \draw[spiralteal!55,line width=0.5pt] (0.17,4.88) rectangle (4.83,5.84);
  \node[anchor=north west,font=\fontsize{5.9pt}{6.9pt}\selectfont\bfseries,text=spiralteal]
    at (0.25,5.78) {Planar spiral \(\Psi\): \(\chi(x)=\ee^{2\pi\ii x_1/L}\)};
  \foreach \k/\ang in {0/0, 1/60, 2/120, 3/180, 4/240, 5/300, 6/360} {
    \pgfmathsetmacro{\sx}{0.48 + \k*0.67}
    \pgfmathsetmacro{\sy}{5.16}
    \draw[spiralteal,line width=0.85pt,->]
      ({\sx-0.13*cos(\ang)},{\sy-0.13*sin(\ang)}) -- ({\sx+0.13*cos(\ang)},{\sy+0.13*sin(\ang)});
    \fill[spiralteal!65] (\sx,\sy) circle (0.9pt);
  }
\end{scope}
\draw[subgray!70,line width=0.65pt] (0.05,4.75) rectangle (4.95,10.35);

% =========================================================================
% PANEL (b): Main result plot, rescaled kinetic energy (E(L; S)+8)/w_L vs Delta s
% Box x in [7.12, 15.40], y in [4.75, 10.35]
% =========================================================================
\node[anchor=north west,font=\footnotesize\bfseries,text=linknavy,inner sep=0pt]
  at (7.12,10.72) {(b) Kinetic energy vs.\ spin reduction (large \(L\))};

\begin{scope}
  \clip (7.12,4.75) rectangle (15.40,10.35);
  \fill[white] (7.12,4.75) rectangle (15.40,10.35);

  \begin{scope}[shift={(7.12,4.75)},x=8.28cm,y=5.60cm]
    % Layer 1: Certified ground-state region (Delta s >= c and 0 <= (E_0+8)/w_L <= 1 - 1/128)
    \fill[certfill!95] (0.35,0.0) rectangle (0.93,0.48);

    % Layer 2: Sharp Pauli EXCLUSION region (0 <= Delta s <= c, y < 1 - 1/256)
    \fill[paulibloom] (0.0,0.0) rectangle (0.35,0.72);
    \begin{scope}
      \clip (0.0,0.0) rectangle (0.35,0.72);
      \foreach \xh in {-0.4,-0.33,...,0.45} {
        \draw[paulired!24,line width=0.45pt] (\xh,0.0) -- ++(0.75,0.75);
      }
    \end{scope}

    % Pauli floor and sharp envelope rising toward 1 as Delta s -> 0
    \draw[paulired,line width=1.6pt] (0.0,0.72) -- (0.35,0.72);
    \draw[paulired,densely dashed,line width=0.9pt] (0.35,0.0) -- (0.35,0.72);
    \draw[paulired!75,densely dotted,line width=0.95pt]
      (0.0,0.90) .. controls (0.09,0.875) and (0.21,0.81) .. (0.35,0.72);

    % Layer 3: Spiral + orthogonal descent upper bound line at y = 0.48 (1 - 1/128)
    \draw[spiralteal,line width=1.8pt] (0.0,0.48) -- (0.93,0.48);
    \foreach \ax in {0.48,0.65,0.82} {
      \draw[spiralteal,->,line width=0.75pt] (\ax,0.48) -- (\ax,0.39);
    }

    % Layer 4: Ferromagnetic reference line y = 0.90 (height 1)
    \draw[subgray!65,densely dashed,line width=0.75pt] (0.0,0.90) -- (0.93,0.90);

    % Singlet right boundary x = 0.93 (Delta s = S_max/L^2, S = 0 for even L)
    \draw[subgray!70,densely dotted,line width=0.8pt] (0.93,0.0) -- (0.93,1.0);

    % Margin bracket highlighting the strict gap between 1 - 1/256 and 1 - 1/128
    \draw[linknavy,<->,line width=0.8pt] (0.295,0.50) -- (0.295,0.70);
    \node[font=\fontsize{5.8pt}{6.6pt}\selectfont\bfseries,text=linknavy,
          fill=white,fill opacity=0.92,text opacity=1,inner sep=1.2pt,rounded corners=1pt,
          anchor=east] at (0.275,0.60) {margin \(\tfrac{1}{256}\wL\)};

    % Direct interior labels (all well inside [0.02, 0.91])
    \node[anchor=west,font=\fontsize{6.1pt}{7.0pt}\selectfont\bfseries,text=linknavy,
          fill=white,fill opacity=0.92,text opacity=1,inner sep=1.4pt,rounded corners=1pt]
      at (0.04,0.945) {Nagaoka point: \(E_F + 8 = \wL\) (exact)};

    \node[font=\fontsize{6.0pt}{7.1pt}\selectfont\bfseries,text=paulired,align=center,
          fill=white,fill opacity=0.92,text opacity=1,inner sep=1.8pt,rounded corners=1.2pt]
      at (0.175,0.23) {Excluded by\\[-0.5pt]sharp Pauli bound\\[-0.5pt]\((m \le c L^2)\)};

    \node[anchor=west,font=\fontsize{5.9pt}{6.9pt}\selectfont,text=paulired,
          fill=white,fill opacity=0.92,text opacity=1,inner sep=1.3pt,rounded corners=1pt]
      at (0.38,0.72) {Pauli floor \(1 - \tfrac{1}{256}\) (Thm.~\ref{thm:pauli})};

    \node[anchor=west,font=\fontsize{5.9pt}{6.9pt}\selectfont\bfseries,text=spiralteal,align=left,
          fill=white,fill opacity=0.92,text opacity=1,inner sep=1.4pt,rounded corners=1pt]
      at (0.39,0.59) {Spiral descent (Thm.~\ref{thm:energy}):\\[-0.5pt]
      \normalfont\(E_0 + 8 \le (1 - \tfrac{1}{128})\wL\)};

    \node[font=\fontsize{5.8pt}{6.9pt}\selectfont\bfseries,text=certamber,align=center]
      at (0.64,0.21) {Every ground multiplet trapped here\\[-0.5pt]
      \normalfont\fontsize{5.6pt}{6.7pt}\selectfont\(\Smax - S \ge c L^2,\;\; 0 \le \tfrac{E_0+8}{\wL} \le 1{-}\tfrac{1}{128}\)\\[-0.5pt]
      \itshape\fontsize{5.4pt}{6.4pt}\selectfont\textcolor{subgray}{(exact \(S_{\mathrm{gs}}/L^2\); \(S=0\) for even \(L\) open)}};

    \node[font=\fontsize{5.5pt}{6.4pt}\selectfont\itshape,text=subgray,rotate=90]
      at (0.965,0.50) {Singlet \(S = 0\) (even \(L\))};
  \end{scope}
\end{scope}
\draw[subgray!70,line width=0.65pt] (7.12,4.75) rectangle (15.40,10.35);

% Nagaoka point at Delta s = 0, height 1 (drawn on top of frame to avoid clipping)
\fill[white] (7.12,{4.75+0.90*5.60}) circle (4.0pt);
\fill[linknavy] (7.12,{4.75+0.90*5.60}) circle (2.8pt);

% Panel (b) y-axis ticks and scale-break indicator (generous clearance from title at x=5.42)
\draw[subgray!75,line width=0.6pt] (7.12,4.75) -- (7.01,4.75);
\node[left=1.5pt,font=\scriptsize] at (7.01,4.75) {\(0\)};
\fill[white] (7.05,5.32) rectangle (7.19,5.52);
\draw[subgray!80,line width=0.6pt] (7.05,5.34) -- (7.19,5.40) (7.05,5.44) -- (7.19,5.50);

\draw[spiralteal,line width=0.75pt] (7.12,{4.75+0.48*5.60}) -- (7.01,{4.75+0.48*5.60});
\node[left=1.5pt,font=\fontsize{6.3pt}{7pt}\selectfont,text=spiralteal]
  at (7.01,{4.75+0.48*5.60}) {\(1{-}1/128\)};

\draw[paulired,line width=0.75pt] (7.12,{4.75+0.72*5.60}) -- (7.01,{4.75+0.72*5.60});
\node[left=1.5pt,font=\fontsize{6.3pt}{7pt}\selectfont,text=paulired]
  at (7.01,{4.75+0.72*5.60}) {\(1{-}1/256\)};

\draw[linknavy,line width=0.75pt] (7.12,{4.75+0.90*5.60}) -- (7.01,{4.75+0.90*5.60});
\node[left=1.5pt,font=\scriptsize,text=linknavy] at (7.01,{4.75+0.90*5.60}) {\(1\)};

\node[rotate=90,font=\scriptsize] at (5.44,7.55) {Rescaled kinetic energy \((E(L; S) + 8)/\wL\)};

% Panel (b) x-axis ticks
\draw[subgray!75,line width=0.6pt] (7.12,4.75) -- (7.12,4.64);
\node[below=1.5pt,font=\scriptsize] at (7.12,4.64) {\(0\)};
\draw[paulired,line width=0.65pt] ({7.12+0.35*8.28},4.75) -- ({7.12+0.35*8.28},4.64);
\node[below=1.5pt,font=\scriptsize,text=paulired] at ({7.12+0.35*8.28},4.64) {\(c\) (witness \(10^{-120}\))};
\draw[subgray!75,line width=0.6pt] ({7.12+0.93*8.28},4.75) -- ({7.12+0.93*8.28},4.64);
\node[below=1.5pt,font=\scriptsize] at ({7.12+0.93*8.28},4.64) {\(\Smax/L^2\)};
\node[font=\scriptsize] at (11.26,3.96) {Fractional spin reduction \(\Delta s = (\Smax - S)/L^2\) (not to linear scale)};

% =========================================================================
% BOTTOM VISUAL KEY (2 columns x 2 rows, strictly within [0.05, 15.40])
% =========================================================================
\draw[subgray!55,line width=0.6pt] (0.05,3.56) -- (15.40,3.56);
\draw[subgray!55,line width=0.6pt] (0.05,2.60) -- (15.40,2.60);

\fill[paulibloom] (0.08,3.16) rectangle (0.38,3.42);
\begin{scope}
  \clip (0.08,3.16) rectangle (0.38,3.42);
  \foreach \xh in {-0.12,-0.02,...,0.42} {
    \draw[paulired!30,line width=0.4pt] (\xh,3.14) -- ++(0.32,0.32);
  }
\end{scope}
\draw[paulired,line width=1.0pt] (0.08,3.42) -- (0.38,3.42);
\node[anchor=west,font=\fontsize{5.9pt}{7.0pt}\selectfont,inner sep=0pt] at (0.48,3.29)
  {\textbf{\textcolor{paulired}{Sharp Pauli}} (Thm.~\ref{thm:pauli}): \(m \le \delta L^2 \Rightarrow \kin \ge (1{-}\varepsilon)\wL\norm{g}^2\)};

\draw[spiralteal,line width=1.8pt] (8.10,3.29) -- (8.40,3.29);
\node[anchor=west,font=\fontsize{5.9pt}{7.0pt}\selectfont,inner sep=0pt] at (8.50,3.29)
  {\textbf{\textcolor{spiralteal}{Spiral descent}} (Thm.~\ref{thm:energy}): \(E_0{+}8 \le (1{-}\tfrac{1}{128})\wL\) (\(\forall L \ge 4\))};

\draw[subgray!22,thin] (0.05,3.07) -- (15.40,3.07);

\fill[certfill] (0.08,2.72) rectangle (0.38,2.98);
\draw[certamber!80,line width=0.8pt] (0.08,2.72) rectangle (0.38,2.98);
\node[anchor=west,font=\fontsize{5.9pt}{7.0pt}\selectfont,inner sep=0pt] at (0.48,2.85)
  {\textbf{\textcolor{certamber}{Ground window}} (Thm.~\ref{thm:main}): every ground sector has \(\Delta s \ge c\)};

\fill[linknavy] (8.25,2.85) circle (2.7pt);
\node[anchor=west,font=\fontsize{5.9pt}{7.0pt}\selectfont,inner sep=0pt] at (8.50,2.85)
  {\textbf{\textcolor{linknavy}{Nagaoka point}} (Thm.~\ref{thm:energy}): \(E_F = -8 + 4\sin^2(\pi/L)\)};
\end{tikzpicture}
\caption{Overview of the two-hole infinite-\(U\) Hubbard model and the main results on the periodic \(L \times L\) square torus. \textbf{(a)}~Microscopic configuration with \(N_e = L^2 - 2\) singly occupied spin-\(1/2\) electrons, two holes \(x, y\), and the planar spin-spiral texture \(\chi(x) = \ee^{2\pi\ii x_1/L}\) used to build the trial state \(\Psi\). \textbf{(b)}~Rescaled shifted kinetic energy \((E(L; S) + 8)/\wL\) (with \(\wL = 4\sin^2(\pi/L)\)) versus fractional spin reduction \(\Delta s = (\Smax - S)/L^2\) for large \(L\). At \(\Delta s = 0\), the fully polarized Nagaoka sector sits exactly at height \(1\); the right endpoint is \(\Smax/L^2 = 1/2 - 1/L^2\) (where \(S = 0\) for even \(L\)). For \(m \le c L^2\), Theorem~\ref{thm:pauli} forbids every physical state from falling below \(1 - 1/256\) (red hatched wall; the dotted curve illustrates the sharp envelope \(1 - \varepsilon\) approaching \(1\) as \(\Delta s \to 0\)), while Theorem~\ref{thm:energy} places the ground-state energy at or below \(1 - 1/128\) (teal line), yielding \(1/(8L^2) \le E_F - E_0 \le 64/L^2\). Every ground multiplet is therefore trapped in the amber window \(\Delta s \ge c > 0\), uniformly across any accidental degeneracies; the exact ground spin value (such as whether \(S = 0\) for even \(L\)) remains open.}
\label{fig:main}
\end{figure}

We prove that the answer is yes (Theorem~\ref{thm:main} and Figure~\ref{fig:main}). Working directly in the projected no-double-occupancy Hilbert space with \(N_e = L^2 - 2\) electrons and zero magnetic flux, we establish both the exact \(O(L^{-2})\) two-sided energy window and a uniform volume-scale spin reduction \(\Smax - S \ge c L^2\) across every ground multiplet on all large periodic square tori. All ten theorems of this development have been formally verified from first principles in Lean~4.36.0~\cite{Lean4,Mathlib}, checked by both Lean's default kernel and the independent external checker \code{con-ron} without numerical diagonalization, floating-point arithmetic, or external axioms.

\subsection{Proof strategy}\label{subsec:strategy}

The proof rests on two complementary bounds on the nonnegative shifted kinetic form \(\kin(g) = \ip{g}{(H + 8)g}\), measured in units of the single-particle gap \(\wL = 4\sin^2(\pi/L)\) on the periodic torus.

\paragraph{1. Exact ferromagnetic energy and spiral descent (Section~\ref{sec:spiral}).}
In the ordered-hole gauge (Section~\ref{sec:gauge}), antisymmetry under exchanging the two hole coordinates prevents both holes from occupying the spatially constant \(k = 0\) orbital simultaneously (Lemma~\ref{lem:zero-mode}). Combined with the one-dimensional cyclic Poincar\'e inequality along rows and columns, this forces \(\kin(g) \ge \wL \norm{g}^2\) in the fully polarized sector (\(m = 0\)), where the two-hole Slater determinant \(\chi(x) - \chi(y)\) with \(\chi(x) = \ee^{2\pi\ii x_1/L}\) achieves equality, fixing \(E_F = -8 + \wL\) exactly.

To beat \(E_F\) by a fixed fraction of \(\wL\), we dress the same Slater determinant by a planar spin-spiral phase \(\prod_{t \in D} \chi(t)\) summed uniformly over all \(2^{L^2 - 2}\) down-spin subsets \(D\). Averaging over spin configurations shows that the bare spiral state \(\Psi\) has the exact ferromagnetic energy expectation \(\ip{\Psi}{H\Psi} = E_F \norm{\Psi}^2\), and that its residual \(R = (H - E_F)\Psi\) is fiberwise orthogonal to the spiral texture at every fixed hole pair \((x, y)\). Toggling the single spin bit at \(x + e_1\) isolates the rightward hop whenever the two holes lie on different rows, giving the lower bound \(\wL \norm{\Psi}^2 \le 8 \norm{R}^2\). A single orthogonal descent step \(\Phi = \Psi - \frac{1}{16} R\) then strictly lowers the kinetic energy to
\[
  E_0 + 8 \le \left(1 - \frac{1}{128}\right)\wL,
\]
yielding the two-sided window \(1/(8L^2) \le E_F - E_0 \le 64/L^2\) for all \(L \ge 4\) (Theorem~\ref{thm:energy}).

\paragraph{2. Sharp Pauli exclusion at vanishing down-spin density (Sections~\ref{sec:paths}--\ref{sec:assembly}).}
Taking the norm of the spin wavefunction at each fixed hole configuration gives a lower bound by the energy of hard-core bosons~\cite[Eq.~(3)]{Becca2000}. This comparison discards the sign under hole exchange. We need to retain that sign to recover the full leading cost \(\wL\) when \(m = o(L^2)\). When a hole hops across a down spin, the spin is displaced by one lattice step, so the hopping operator couples distinct spin configurations \(D\) and spoils a naive row-by-row Fourier analysis. To restore the sharp coefficient \(1\) in the cyclic Poincar\'e inequality whenever \(m/L^2\) is small, we combine four ingredients:
\begin{itemize}
  \item \emph{Two-row spin-restoring paths without logarithmic loss (Section~\ref{sec:paths}):} pairing each row with an adjacent auxiliary row and using single-plaquette four-step loops, we compare \(g(u_{i+n}, y, D)\) with \(g(u_i, y, D)\) at the \emph{exact same} spin configuration \(D\) whenever both endpoints hold up spins. Weighting by an adaptive maximal-excess radius \(R_A(i)\) and summing over offsets \(0 \le n < L\) \emph{at the arrival configuration} produces a uniform constant with no \(\log L\) penalty.
  \item \emph{Variable-radius tent interpolation and periodic primitive (Section~\ref{sec:sharp}):} averaging over up spins in a tent kernel of radius \(R_A(x)\) produces a smoothed row wavefunction \(v\) that agrees verbatim with \(g\) on all good edges (outside the exceptional set \(B(A)\) of size at most \(4096\abs{A}\)). Subtracting the periodic primitive \(q\) of the centered exceptional gradient \(\1_{B(A)}\nabla v - \avg(\1_{B(A)}\nabla v)\) before invoking the cyclic Poincar\'e inequality preserves the exact coefficient \(1\) on all good edges while isolating the exceptional gradient at cost proportional to \(L\abs{A}\norm{\nabla v}^2\).
  \item \emph{Two-stage displacement averaging (Section~\ref{sec:assembly}):} to bound the probability mass on \(B(A)\) and on dense rows without assuming uniform hole distribution, we average first along rows and then along columns using the \emph{actual} spin-transport walk. The two stages yield an exceptional-mass bound \(O(r^2 E + (m/r^2)\norm{g}^2)\) at scale \(r = \lfloor L/T \rfloor\).
  \item \emph{Highest-weight \(SU(2)\) reduction (Sections~\ref{sec:gauge} and~\ref{sec:assembly}):} because \(H\) commutes with total spin \(S^2\) and the ladder operators \(S^\pm\), every ground multiplet of total spin \(S \ge 0\) contains a nonzero highest-weight ground eigenstate with exactly \(m = \Smax - S\) down spins. Taking \(\varepsilon = 1/256\) in Theorem~\ref{thm:pauli} gives \(\kin(g) \ge (1 - 1/256)\wL \norm{g}^2\) whenever \(L \ge 10^{50}\) and \(m \le 10^{-120} L^2\), contradicting \(E_0 + 8 \le (1 - 1/128)\wL\) and forcing \(\Smax - S \ge 10^{-120} L^2\) in every ground sector.
\end{itemize}

\subsection{Organization}\label{subsec:org}

Section~\ref{sec:model} defines the microscopic electron and ordered-hole representations and states the main results (Theorems~\ref{thm:main}, \ref{thm:energy}, and~\ref{thm:pauli}). Section~\ref{sec:gauge} proves the fermionic sign-gauge equivalence, the Dirichlet identity, finite-box spectral attainment, and the highest-weight reduction. Section~\ref{sec:spiral} proves zero-mode exclusion, the exact ferromagnetic energy \(E_F = -8 + \wL\), and the spiral descent energy window. Section~\ref{sec:paths} constructs the plaquette exchange bound, two-row spin-restoring paths, and the logarithm-free scale sum. Section~\ref{sec:sharp} develops the variable-radius tent interpolant and periodic primitive to obtain the sharp single-row variance inequality. Section~\ref{sec:assembly} executes the two-stage displacement average and completes the proofs of Theorems~\ref{thm:pauli} and~\ref{thm:main}. Section~\ref{sec:discussion} discusses physical implications and open problems, and Appendix~\ref{app:verification} records the concordance and kernel verification of the accompanying Lean~4.36.0 formalization (publicly available at \url{https://github.com/takkyu2/nagaoka-two-holes-lean} and archived on Zenodo at \url{https://doi.org/10.5281/zenodo.25562090}).

\section{Model and main results}\label{sec:model}

\subsection{Microscopic model}\label{subsec:model-def}

For an integer \(L \ge 1\), let \(X = (\Z / L\Z)^2\) be the periodic \(L \times L\) square torus of \(V = L^2\) sites, with unit lattice steps \(e_1 = (1, 0)\) and \(e_2 = (0, 1)\). Throughout, sums over the four directed nearest-neighbor steps \((e_1, -e_1, e_2, -e_2)\) are counted with multiplicity (so all algebraic identities remain valid at \(L = 2\), where \(e_b = -e_b\)); whenever \(L \ge 4\), the four steps are pairwise distinct and nonzero. The physical two-hole problem requires \(L \ge 2\) (at \(L = 1\) there is no pair of distinct sites), and we consider spin-\(1/2\) electrons with one orbital per site, zero magnetic flux, and strictly excluded double occupancy (\(U = \infty\)) at fixed electron number \(N_e = L^2 - 2\) (exactly two holes). The maximum possible total spin is
\[
  \Smax(L) = \frac{L^2 - 2}{2}.
\]

A basis configuration is specified by two vacancy coordinates \(x, y \in X\) and the subset \(D \subseteq X\) of sites carrying down-spin electrons; all remaining sites in \(X \setminus (\{x, y\} \cup D)\) carry up-spin electrons. We call \((x, y, D)\) \emph{legal}, written \(\mathrm{Legal}(x, y, D)\), if
\[
  x \ne y, \qquad x \notin D, \qquad y \notin D.
\]
Write \(\mathrm{occ}(x, y) = X \setminus \{x, y\}\) for the set of \(L^2 - 2\) occupied sites, so \(\mathrm{Legal}(x, y, D)\) holds if and only if \(x \ne y\) and \(D \subseteq \mathrm{occ}(x, y)\). For any sites \(a, b \in X\), let \(\tau_{ab}\) denote the transposition swapping \(a\) and \(b\) (acting on subsets \(D \subseteq X\) as \(t \in \tau_{ab} D \iff \tau_{ab}(t) \in D\)). Because the empty sites carry no down spins, swapping a vacancy \(x\) with a neighboring occupied site \(z\) transports the electron's spin from \(z\) to \(x\) by updating \(D \mapsto \tau_{xz} D\).

Let \(\mathcal W(X) = \{g : X \times X \times 2^X \to \C\}\) denote the finite-dimensional space of wavefunctions, equipped with the real inner product and squared \(\ell^2\) norm
\[
  \ip{f}{g}_{\R} = \sum_{D \subseteq X} \sum_{y \in X} \sum_{x \in X} \re\bigl(f(x, y, D)\,\overline{g(x, y, D)}\bigr),
  \qquad
  \norm{g}^2 = \ip{g}{g}_{\R} = \sum_{D, y, x} \abs{g(x, y, D)}^2.
\]
We also write \((\mathrm{turn}\,g)(x, y, D) = g(y, x, D)\) and \((\mathrm{restrict}\,g)(x, y, D) = \1_{\mathrm{Legal}(x, y, D)}\,g(x, y, D)\).

\paragraph{Microscopic electron representation.}
Fix any bijection \(\rho : X \to \{0, 1, \dots, V - 1\}\) ordering the lattice sites, and form the site-ordered Fock basis states
\[
  \lvert \{x, y\}, D\rangle_\rho
  = \prod_{i \in \mathrm{occ}(x, y)}^{\rho\text{-increasing}} c_{i, \sigma_i(D)}^\dagger \lvert 0\rangle,
\]
where \(\sigma_i(D) = \downarrow\) for \(i \in D\) and \(\sigma_i(D) = \uparrow\) otherwise. A physical two-hole electron state is represented by an amplitude \(F \in \mathcal W(X)\) satisfying the predicate \(\mathrm{Electron}(F)\):
\[
  F(y, x, D) = F(x, y, D) \quad (\forall x, y, D),
  \qquad
  \neg\mathrm{Legal}(x, y, D) \implies F(x, y, D) = 0.
\]
Because each unordered vacancy pair \(\{x, y\}\) is summed twice in
\[
  \lvert\Psi\rangle = \frac{1}{2}\sum_{x, y, D} F(x, y, D)\,\lvert\{x, y\}, D\rangle_\rho,
\]
the physical squared norm is \(\norm{\Psi}_{\mathrm{el}}^2 = \frac{1}{2}\norm{F}^2\); normalized electron states therefore satisfy \(\norm{F}^2 = 2\).

Consider the projected nearest-neighbor Hubbard hopping Hamiltonian with bare electron hopping amplitude \(+1\),
\[
  H_{\mathrm{el}} = \cP \sum_{x \in X} \sum_{a \in \{\pm e_1, \pm e_2\}} \sum_{\sigma \in \{\uparrow, \downarrow\}} c_{x+a, \sigma}^\dagger c_{x, \sigma} \cP,
\]
where \(\cP\) projects onto states with no doubly occupied sites. On every even-\(L\) bipartite torus, the staggered sublattice unitary \(\prod_{x \in X} (-1)^{(x_1 + x_2) n_x}\) maps bare hopping \(+1\) unitarily onto the standard textbook convention \(-1\) without changing the spin operators or the spectrum. Acting on a Fock state with vacancies \(\{z, y\}\) (\(z = x + a\)), moving the electron from \(x\) to \(z\) annihilates at \(x\) (passing \(\mathrm{before}_\rho(x; z, y)\) occupied sites) and creates at \(z\) (passing \(\mathrm{before}_\rho(z; x, y)\) occupied sites), where
\begin{align*}
  \mathrm{before}_\rho(t; a, b) &= \bigl\lvert \{i \in X \setminus \{a, b\} : \rho(i) < \rho(t)\} \bigr\rvert,\\
  \mathrm{carSign}_\rho(x, y, z) &= (-1)^{\mathrm{before}_\rho(z; x, y) + \mathrm{before}_\rho(x; z, y)}.
\end{align*}
Setting \((T_a^{\mathrm{el},\rho} F)(x, y, D) = \mathrm{carSign}_\rho(x, y, x + a)\,F(x + a, y, \tau_{x, x+a} D)\) and writing \(A_\rho^{\mathrm{el}} F = \sum_{a \in \{\pm e_1, \pm e_2\}} T_a^{\mathrm{el},\rho} F\), the microscopic projected electron Hamiltonian acts on \(F \in \mathcal W(X)\) by
\begin{equation}\label{eq:electron-H}
  H_\rho^{\mathrm{el}} F = \mathrm{restrict}\bigl(A_\rho^{\mathrm{el}} F + \mathrm{turn}(A_\rho^{\mathrm{el}} F)\bigr).
\end{equation}

\paragraph{Ordered-hole gauge.}
As in T\'oth's representation~\cite[Section~2]{Toth1991}, we transfer the fermionic antisymmetry to the ordered hole coordinates. For two holes we write \(\mathrm{Physical}(g)\) if
\[
  g(y, x, D) = -g(x, y, D) \quad (\forall x, y, D),
  \qquad
  \neg\mathrm{Legal}(x, y, D) \implies g(x, y, D) = 0.
\]
For any lattice step \(a \in X\), define the unitary transport operator \((T_a g)(x, y, D) = g(x + a, y, \tau_{x, x+a} D)\) and the one-hole hopping sum \(A g = T_{e_1} g + T_{-e_1} g + T_{e_2} g + T_{-e_2} g\). The projected hopping Hamiltonian in the ordered-hole gauge is
\begin{equation}\label{eq:hole-H}
  H g = \mathrm{restrict}\bigl(-(A g + \mathrm{turn}(A(\mathrm{turn}\,g)))\bigr),
\end{equation}
which on legal configurations \((x, y, D)\) and physical \(g\) takes the explicit form \((Hg)(x, y, D) = (Ag)(y, x, D) - (Ag)(x, y, D) = -\sum_{a \in \{\pm e_1, \pm e_2\}}\bigl[g(x+a, y, \tau_{x, x+a} D) + g(x, y+a, \tau_{y, y+a} D)\bigr]\). Section~\ref{sec:gauge} shows that the site-ordering phase gauge
\begin{equation}\label{eq:gauge-map}
  \eta_\rho(x, y) = (-1)^{\rho(x) + \rho(y) + \1_{\rho(y) < \rho(x)}},
  \qquad
  (\mathcal U_\rho F)(x, y, D) = \frac{\eta_\rho(x, y)}{\sqrt{2}}\,F(x, y, D)
\end{equation}
is an invertible isometry (\(\norm{\mathcal U_\rho F}^2 = \norm{F}^2/2\)) intertwining \(H_\rho^{\mathrm{el}}\) with \(H\) and preserving all total-spin eigenspaces.

\paragraph{Kinetic quadratic form and \(SU(2)\) spin sectors.}
Write \(E(g) = \ip{Hg}{g}_{\R}\) for the energy quadratic form and define the nonnegative shifted kinetic form
\begin{equation}\label{eq:kinetic-def}
  \kin(g) = \sum_{a \in \{e_1, e_2\}} \Bigl(\norm{(T_a - 1) g}^2 + \norm{(T_a - 1)(\mathrm{turn}\,g)}^2\Bigr).
\end{equation}
For \(m \in \Nat\), we say \(g\) has \emph{fixed down-spin weight \(m\)}, written \(\mathrm{Weight}_m(g)\), if \(g(x, y, D) = 0\) whenever \(\abs{D} \ne m\). The total-spin raising, lowering, \(z\)-magnetization, and Casimir operators on \(\mathcal W(X)\) are defined by
\begin{align*}
  (S^+ g)(x, y, D) &= \sum_{i \in X \setminus D} g(x, y, D \cup \{i\}),
  &
  (S^- g)(x, y, D) &= \1_{\mathrm{Legal}(x, y, D)} \sum_{i \in D} g(x, y, D \setminus \{i\}),
  \\
  (S^z g)(x, y, D) &= \bigl(\Smax(L) - \abs{D}\bigr) g(x, y, D),
  &
  S^2 g &= S^- S^+ g + S^z(S^z + 1) g.
\end{align*}
For \(S \in \R\), we write \(\mathrm{Spin}_S(g)\) for the Casimir eigenvalue equation \(S^2 g = S(S+1) g\); physical total spins correspond to \(S \ge 0\). Letting
\[
  \mathcal U(X) = \{g \in \mathcal W(X) : \mathrm{Physical}(g),\ \norm{g}^2 = 1\},
  \qquad
  \mathcal U_S(X) = \{g \in \mathcal U(X) : \mathrm{Spin}_S(g)\},
\]
we define the ground-state energy, the spin-\(S\) minimum, and the fully polarized ferromagnetic minimum by
\[
  E_0(L) = \inf_{g \in \mathcal U(X)} E(g),
  \qquad
  E(L; S) = \inf_{g \in \mathcal U_S(X)} E(g),
  \qquad
  E_F(L) = E\bigl(L; \Smax(L)\bigr),
\]
with the convention \(\inf \varnothing = 0\) for empty sets (matching Lean's real infimum \code{sInf}; for all \(L \ge 3\), \(E_0(L) < 0\), so no empty sector can satisfy \(E(L; S) = E_0(L)\)). Throughout the paper, set
\[
  \wL = 4\sin^2\!\left(\frac{\pi}{L}\right).
\]

\subsection{Main theorems}\label{subsec:main-theorems}

Our principal result proves that the two-hole ground-state energy lies strictly below the ferromagnetic energy at scale \(\Theta(L^{-2})\) and that every ground multiplet exhibits a volume-scale reduction in total spin.

\begin{theorem}[Macroscopic spin reduction from two holes]\label{thm:main}
There exist universal constants \(c, c_1, c_2 > 0\) and an integer threshold \(L_0 \ge 4\) such that for every even integer \(L \ge L_0\):
\begin{enumerate}
  \item The total energy advantage over full spin polarization obeys the two-sided window
  \[
    \frac{c_1}{L^2} \le E_F(L) - E_0(L) \le \frac{c_2}{L^2}.
  \]
  \item There exists \(S \ge 0\) such that the spin sector \(\mathcal U_S(X)\) is nonempty and \(E(L; S) = E_0(L)\).
  \item Every real \(S\) satisfying \(E(L; S) = E_0(L)\) obeys the macroscopic spin reduction
  \[
    \Smax(L) - S \ge c L^2.
  \]
\end{enumerate}
More explicitly, for the bare hopping-\(+1\) Hamiltonian directly, one may take \(c = 10^{-120}\), \(c_1 = 1/8\), \(c_2 = 64\), and \(L_0 = 10^{50}\) without requiring \(L\) to be even: for every integer \(L \ge 10^{50}\),
\begin{enumerate}
  \item[\emph{(a)}] every \(S \in \R\) with \(E(L; S) = E_0(L)\) satisfies \(\Smax(L) - S \ge 10^{-120} L^2\);
  \item[\emph{(b)}] every nonzero physical eigenstate \(g\) with \(H g = E_0(L) g\) satisfies \(m > 10^{-120} L^2\) whenever \(\mathrm{Weight}_m(g)\), and \(\Smax(L) - S \ge 10^{-120} L^2\) whenever \(\mathrm{Spin}_S(g)\);
  \item[\emph{(c)}] for every site ordering \(\rho\), every nonzero electron eigenstate \(F\) with \(\mathrm{Electron}(F)\), \(H_\rho^{\mathrm{el}} F = E_0(L) F\), and \(\mathrm{Spin}_S(F)\) satisfies \(\Smax(L) - S \ge 10^{-120} L^2\).
\end{enumerate}
\end{theorem}

Theorem~\ref{thm:main} is obtained by combining two independent results that hold across the finite tori: a quantitative variational upper bound from a corrected planar spiral state, and a sharp finite-volume Pauli exclusion lower bound at vanishing down-spin density.

\begin{theorem}[Exact saturated energy and \(O(L^{-2})\) energy window]\label{thm:energy}
For every integer \(L \ge 4\),
\[
  E_F(L) + 8 = \wL = 4\sin^2\!\left(\frac{\pi}{L}\right),
  \qquad
  0 \le E_0(L) + 8 \le \left(1 - \frac{1}{128}\right)\bigl(E_F(L) + 8\bigr),
\]
and consequently
\[
  \frac{1}{8} \le \bigl(E_F(L) - E_0(L)\bigr) L^2 \le 64.
\]
\end{theorem}

\begin{theorem}[Sharp Pauli exclusion at vanishing down-spin density]\label{thm:pauli}
For every \(\varepsilon > 0\), there exist \(\delta > 0\) and an integer \(L_0 \ge 1\) such that for every integer \(L \ge L_0\), every integer \(m \ge 0\) with \(m \le \delta L^2\), and every \(g \in \mathcal W(X)\) satisfying \(\mathrm{Physical}(g)\) and \(\mathrm{Weight}_m(g)\),
\[
  (1 - \varepsilon)\,\wL\,\norm{g}^2 \le \kin(g).
\]
\end{theorem}

\begin{remark}[Scope and conservative witnesses]\label{rem:scope}
The numerical witnesses \(c = 10^{-120}\), \(c_1 = 1/8\), \(c_2 = 64\), and \(L_0 = 10^{50}\) in Theorem~\ref{thm:main} are deliberately conservative analytical existence bounds rather than sharp thresholds. Our theorems establish a uniform volume-scale spin drop across every ground multiplet, including any accidental degeneracies between distinct spin sectors, but do not determine the exact ground-state spin (in particular, whether the ground state is a spin singlet \(S = 0\) for even \(L\)), the limiting spin density, the total ground-state momentum, or the first excitation gap above \(E_0(L)\). Likewise, double occupancy is strictly excluded (\(U = \infty\)) in every finite box at fixed particle number \(N_e = L^2 - 2\); no claim is made here about finite repulsion \(U < \infty\), two-hole binding across different particle numbers, higher spatial dimensions, or positive hole density.
\end{remark}

\section{Hole gauge and spin symmetry}\label{sec:gauge}

In this section we verify that the ordered-hole Hamiltonian \(H\) in~\eqref{eq:hole-H} is unitarily equivalent to the microscopic site-ordered electron Hamiltonian \(H_\rho^{\mathrm{el}}\) in~\eqref{eq:electron-H} for every site ordering \(\rho\), establish the Dirichlet identity and finite-box spectral attainment, and prove the highest-weight \(SU(2)\) reduction.

\subsection{Fermionic sign gauge}\label{subsec:fermion-gauge}

\begin{proposition}[Microscopic model and electron spectrum]\label{prop:gauge}
Let \(L \ge 4\) and let \(\rho : X \to \{0, \dots, L^2 - 1\}\) be any bijection.
\begin{enumerate}
  \item \(\abs{X} = L^2\), and the four nearest-neighbor steps \(\{e_1, -e_1, e_2, -e_2\}\) are distinct and nonzero.
  \item The map \(\mathcal U_\rho\) in~\eqref{eq:gauge-map}, with inverse \((\mathcal U_\rho^{-1} g)(x, y, D) = \sqrt{2}\,\eta_\rho(x, y)\,g(x, y, D)\), is a bijection from \(\{F : \mathrm{Electron}(F)\}\) onto \(\{g : \mathrm{Physical}(g)\}\) satisfying
  \[
    \norm{\mathcal U_\rho F}^2 = \frac{1}{2}\norm{F}^2,
    \qquad
    \mathcal U_\rho(H_\rho^{\mathrm{el}} F) = H(\mathcal U_\rho F),
    \qquad
    \mathrm{Spin}_S(\mathcal U_\rho F) \iff \mathrm{Spin}_S(F)
  \]
  for all \(F\) with \(\mathrm{Electron}(F)\) and all \(S \in \R\); moreover \(\mathrm{Electron}(H_\rho^{\mathrm{el}} F)\).
  \item There exists \(F\) with \(\mathrm{Electron}(F)\), \(\norm{F}^2 = 2\), and \(H_\rho^{\mathrm{el}} F = E_0(L) F\). Furthermore, the electron Rayleigh expectation sets agree verbatim with the ordered-hole ones:
  \begin{align*}
    \bigl\{\tfrac{1}{2}\ip{H_\rho^{\mathrm{el}} F}{F}_{\R} : \mathrm{Electron}(F),\ \norm{F}^2 = 2\bigr\}
      &= \{E(g) : g \in \mathcal U(X)\}, \\
    \bigl\{\tfrac{1}{2}\ip{H_\rho^{\mathrm{el}} F}{F}_{\R} : \mathrm{Electron}(F),\ \norm{F}^2 = 2,\ \mathrm{Spin}_S(F)\bigr\}
      &= \{E(g) : g \in \mathcal U_S(X)\}
  \end{align*}
  for every \(S \in \R\).
\end{enumerate}
\end{proposition}

\begin{proof}
Part~(1) is immediate in \((\Z/L\Z)^2\) for \(L \ge 4\), since \(1 \ne 0\) and \(1 \ne -1\) in \(\Z/L\Z\).

For part~(2), the phase \(\eta_\rho(x, y) \in \{\pm 1\}\) satisfies \(\eta_\rho(x, y)^2 = 1\) and, for \(x \ne y\), \(\eta_\rho(y, x) = -\eta_\rho(x, y)\) because exactly one of \(\rho(y) < \rho(x)\) or \(\rho(x) < \rho(y)\) holds. Hence \(\mathcal U_\rho\) and \(\mathcal U_\rho^{-1}\) are mutual inverses, interchange symmetry and antisymmetry in \((x, y)\) (with diagonal \(x = y\) vanishing by legality), and satisfy \(\norm{\mathcal U_\rho F}^2 = \norm{F}^2 / 2\). By polarization of \(\norm{\mathcal U_\rho(F + G)}^2 = \norm{F + G}^2/2\), we also obtain \(\ip{\mathcal U_\rho F}{\mathcal U_\rho G}_{\R} = \frac{1}{2}\ip{F}{G}_{\R}\).

The intertwining identity rests on a parity cancellation for pairwise distinct \(x, y, z \in X\). For any \(t \in X\) and \(a \ne b\), counting the elements of \(\{i : \rho(i) < \rho(t)\} \setminus \{a, b\}\) gives
\[
  \mathrm{before}_\rho(t; a, b) = \rho(t) - \1_{\rho(a) < \rho(t)} - \1_{\rho(b) < \rho(t)}.
\]
Summing \(\mathrm{before}_\rho(z; x, y) + \mathrm{before}_\rho(x; z, y)\) and noting that \(\1_{\rho(x) < \rho(z)} + \1_{\rho(z) < \rho(x)} = 1\) yields
\[
  \bigl(\rho(x) + \rho(y) + \1_{\rho(y) < \rho(x)}\bigr)
  + \mathrm{before}_\rho(z; x, y) + \mathrm{before}_\rho(x; z, y)
  \equiv \rho(z) + \rho(y) + \1_{\rho(y) < \rho(z)} + 1 \pmod{2}.
\]
Consequently,
\begin{equation}\label{eq:fermion-phase}
  \eta_\rho(x, y)\,\mathrm{carSign}_\rho(x, y, z) = -\eta_\rho(z, y)
  \qquad (x, y, z\ \text{pairwise distinct}).
\end{equation}
For any nonzero step \(a \in X\), \(\mathrm{Electron}(F)\), and legal \((x, y, D)\), if \(x + a = y\) then both \(F(x+a, y, \tau_{x, x+a} D)\) and \((\mathcal U_\rho F)(x+a, y, \tau_{x, x+a} D)\) vanish; if \(x + a \ne y\), then \(x, y, x+a\) are pairwise distinct and~\eqref{eq:fermion-phase} gives
\[
  \frac{\eta_\rho(x, y)}{\sqrt{2}}(T_a^{\mathrm{el},\rho} F)(x, y, D)
  = -\bigl(T_a (\mathcal U_\rho F)\bigr)(x, y, D).
\]
Summing over \(a \in \{\pm e_1, \pm e_2\}\) yields \(\frac{\eta_\rho(x, y)}{\sqrt{2}}(A_\rho^{\mathrm{el}} F)(x, y, D) = -(A(\mathcal U_\rho F))(x, y, D)\). Applying the same identity with \((x, y)\) swapped and using \(\eta_\rho(y, x) = -\eta_\rho(x, y)\) gives
\[
  \frac{\eta_\rho(x, y)}{\sqrt{2}}(A_\rho^{\mathrm{el}} F)(y, x, D)
  = \bigl(A(\mathcal U_\rho F)\bigr)(y, x, D).
\]
Adding the two lines on legal \((x, y, D)\) yields \(\mathcal U_\rho(H_\rho^{\mathrm{el}} F) = H(\mathcal U_\rho F)\), because on physical \(g = \mathcal U_\rho F\) we have \(\mathrm{turn}\,g = -g\) and hence \((Hg)(x, y, D) = (Ag)(y, x, D) - (Ag)(x, y, D)\). Since \(H\) preserves \(\mathrm{Physical}\) (Proposition~\ref{prop:spectrum} below), applying \(\mathcal U_\rho^{-1}\) shows \(\mathrm{Electron}(H_\rho^{\mathrm{el}} F)\). Finally, \(S^+\), \(S^-\), and \(S^z\) act solely on \(D\) at fixed \((x, y)\), so they commute with multiplication by \(\eta_\rho(x, y)/\sqrt{2}\). Thus \(\mathcal U_\rho(S^2 F) = S^2(\mathcal U_\rho F)\), which implies \(\mathrm{Spin}_S(\mathcal U_\rho F) \iff \mathrm{Spin}_S(F)\).

Part~(3) follows immediately from part~(2) and the existence of a normalized ground eigenstate \(g \in \mathcal U(X)\) of \(H\) (Proposition~\ref{prop:spectrum}), setting \(F = \mathcal U_\rho^{-1} g\).
\end{proof}

\subsection{Dirichlet form and highest-weight reduction}\label{subsec:dirichlet-hw}

\begin{proposition}[Dirichlet identity and finite-box attainment]\label{prop:spectrum}
Let \(L \ge 4\) (all statements hold already for \(L \ge 2\)).
\begin{enumerate}
  \item For every physical \(g\), \(H g\) is physical, \(H\) is symmetric on physical states (\(\ip{H g}{f}_{\R} = \ip{g}{H f}_{\R}\)), and
  \begin{equation}\label{eq:dirichlet}
    \kin(g) = E(g) + 8\norm{g}^2,
    \qquad
    0 \le \kin(g) \le 16\norm{g}^2,
    \qquad
    -8\norm{g}^2 \le E(g) \le 8\norm{g}^2.
  \end{equation}
  \item There exists \(g \in \mathcal U(X)\) with \(H g = E_0(L) g\).
  \item The saturated sector \(\mathcal U_{\Smax(L)}(X)\) is nonempty, there exists \(S \ge 0\) with \(\mathcal U_S(X)\) nonempty and \(E(L; S) = E_0(L)\), and for every \(S \in \R\) with \(\mathcal U_S(X)\) nonempty there exists \(g \in \mathcal U_S(X)\) satisfying \(H g = E(L; S) g\).
\end{enumerate}
\end{proposition}

\begin{proof}
For every step \(a \in X\), the map \((x, D) \mapsto (x+a, \tau_{x, x+a} D)\) is a bijection of \(X \times 2^X\) with inverse \((x, D) \mapsto (x-a, \tau_{x, x-a} D)\). Therefore \(T_a\) is isometric (\(\norm{T_a g}^2 = \norm{g}^2\)) with adjoint \(T_{-a}\). Expanding \(\norm{T_a g - g}^2\) gives
\[
  \norm{(T_a - 1) g}^2 = 2\norm{g}^2 - \ip{T_a g}{g}_{\R} - \ip{T_{-a} g}{g}_{\R} \le 4\norm{g}^2,
\]
and summing over \(a \in \{e_1, e_2\}\) gives \(\sum_{a \in \{e_1, e_2\}} \norm{(T_a - 1) g}^2 = 4\norm{g}^2 - \ip{A g}{g}_{\R} \in [0, 8\norm{g}^2]\).

For any physical \(g\), we have \(\mathrm{turn}\,g = -g\), so \(H g\) vanishes on illegal configurations and satisfies \((H g)(x, y, D) = (A g)(y, x, D) - (A g)(x, y, D)\) on legal configurations, which is antisymmetric in \((x, y)\); hence \(\mathrm{Physical}(H g)\). Because \(\mathrm{restrict}\) drops out against any physical state \(f\) (whose support lies inside \(\mathrm{Legal}\)),
\[
  \ip{H g}{f}_{\R} = -\ip{A g}{f}_{\R} - \ip{A(\mathrm{turn}\,g)}{\mathrm{turn}\,f}_{\R},
\]
which is symmetric in \((g, f)\) because \(A\) is symmetric. Setting \(f = g\) and using \(\norm{\mathrm{turn}\,g}^2 = \norm{g}^2\) gives~\eqref{eq:dirichlet} immediately.

To verify attainment, observe that \(\mathcal U(X)\) and \(\mathcal U_S(X)\) are closed subsets of the unit sphere in the finite-dimensional space \(\mathcal W(X)\), hence compact, and \(g \mapsto E(g)\) is continuous. Since \(L \ge 2\), the state \(b(x, y, D) = \1_{(x, y, D) = (0, e_1, \varnothing)} - \1_{(x, y, D) = (e_1, 0, \varnothing)}\) is nonzero, physical, and has \(\mathrm{Weight}_0(b)\), so \(S^+ b = 0\) and \(\mathrm{Spin}_{\Smax(L)}(b)\). Normalizing \(b\) shows that \(\mathcal U_{\Smax(L)}(X)\) and \(\mathcal U(X)\) are nonempty, so \(E_0(L)\) and every nonempty \(E(L; S)\) are attained by minimizers.

To see that every minimizer is an eigenstate, take any physical \(g\) and let \(r = H g - E_0(L) g\). Because \(r\) is physical, \(E(r) \le 8\norm{r}^2\) and \(E_0(L) \ge -8\). Testing the variational inequality \(E_0(L)\norm{h}^2 \le E(h)\) at \(h = g - \frac{1}{16} r\) and expanding using \(\ip{H g}{r}_{\R} - E_0(L)\ip{g}{r}_{\R} = \norm{r}^2\) yields
\[
  E_0(L)\left(\norm{g}^2 - \frac{1}{8}\ip{g}{r}_{\R} + \frac{1}{256}\norm{r}^2\right)
  \le E(g) - \frac{1}{8}\ip{H g}{r}_{\R} + \frac{1}{256} E(r),
\]
which rearranges via \(E(r) - E_0(L)\norm{r}^2 \le 16\norm{r}^2\) to the quantitative descent bound
\begin{equation}\label{eq:descent}
  \norm{H g - E_0(L) g}^2 \le 16\bigl(E(g) - E_0(L)\norm{g}^2\bigr).
\end{equation}
If \(g \in \mathcal U(X)\) attains \(E_0(L)\), then~\eqref{eq:descent} forces \(H g = E_0(L) g\). Because \(H\) commutes with \(S^2\) (proved in Lemma~\ref{lem:su2} below), the same descent argument applied via the homogeneous variational inequality \(E(L; S)\norm{h}^2 \le E(h)\) on the physical spin-\(S\) linear subspace at \(h = g - \frac{1}{16}(H g - E(L; S) g)\) proves that every minimizer in a nonempty sector \(\mathcal U_S(X)\) satisfies \(H g = E(L; S) g\). Finally, applying Proposition~\ref{prop:hw} below to a normalized ground eigenstate produces a highest-weight ground eigenstate \(f\) with \(S = \Smax(L) - m \ge 0\), showing that \(\mathcal U_S(X)\) is nonempty and \(E(L; S) = E_0(L)\).
\end{proof}

We now record the exact \(SU(2)\) algebra on physical states and the highest-weight reduction used to convert any ground spin multiplet into a state of fixed down-spin count \(m = \Smax(L) - S\). For \(k \in \Nat\), write \((\mathrm{block}_k g)(x, y, D) = \1_{\abs{D} = k}\,g(x, y, D)\) for the projection onto the \(k\)-down-spin subspace.

\begin{lemma}[\(SU(2)\) commutation with \(H\)]\label{lem:su2}
For every \(L \ge 1\) and physical \(f, g \in \mathcal W(X)\):
\begin{enumerate}
  \item \(S^+ f\) and \(S^- f\) are physical, \(\ip{S^+ f}{g}_{\R} = \ip{f}{S^- g}_{\R}\), and
  \[
    (S^+ S^- - S^- S^+) f = 2 S^z f.
  \]
  \item \(S^+\), \(S^-\), \(\mathrm{block}_k\), and \(S^2\) all commute with \(H\) on physical states, and \(\mathrm{block}_k\) commutes with \(S^2\).
\end{enumerate}
\end{lemma}

\begin{proof}
Preservation of \(\mathrm{Physical}\) by \(S^+\) and \(S^-\) is immediate from the definitions. For any site \(i \in X\), the bit-flip involution \(\mathrm{toggle}_i(D) = D \setminus \{i\}\) if \(i \in D\) and \(D \cup \{i\}\) otherwise pairs the summands of \(\ip{S^+ f}{g}_{\R}\) and \(\ip{f}{S^- g}_{\R}\) (dropping \(\mathrm{restrict}\) against physical \(f\)), proving adjointness. On any legal \((x, y, D)\), let \(U = \mathrm{occ}(x, y) \setminus D\) be the set of up-spin sites; expanding \((S^+ S^- - S^- S^+) f(x, y, D)\) cancels all off-diagonal terms \(i \in U, j \in D\) and leaves \((\abs{U} - \abs{D}) f(x, y, D) = 2(\Smax(L) - \abs{D}) f(x, y, D)\), since \(\abs{U} + \abs{D} = L^2 - 2\).

For commutation with \(H\), reindexing the sum in \(S^+\) by \(\tau_{x, x+a}\) shows \(S^+(T_a g) = T_a(S^+ g)\) on all of \(\mathcal W(X)\). Moreover, if \(x \ne y\) and \(\neg\mathrm{Legal}(x, y, D)\), then \(T_a g(x, y, D) = 0\) for every physical \(g\) (by legality of the reverse move), so \((H g)(x, y, D) = (A g)(y, x, D) - (A g)(x, y, D)\) holds for \emph{all} \(x \ne y\) and all \(D\) without restriction; for \(x = y\), both \((S^+ H g)(x, x, D)\) and \((H S^+ g)(x, x, D)\) vanish by antisymmetry. Hence \(S^+ H g = H S^+ g\). Adjointness against all physical test functions immediately implies \(S^- H g = H S^- g\). Since \(\tau_{x, x+a}\) preserves \(\abs{D}\), \(H\) commutes with every weight-diagonal operator (in particular \(\mathrm{block}_k\) and \(S^z\)), and therefore \(H S^2 g = S^2 H g\). Finally, \(S^- S^+\) preserves \(\abs{D}\), so \(\mathrm{block}_k\) commutes with \(S^2\).
\end{proof}

\begin{proposition}[Highest-weight reduction]\label{prop:hw}
Let \(L \ge 1\), \(E \in \R\), and let \(g \in \mathcal W(X)\) be a nonzero physical eigenstate with \(H g = E g\). Then there exist integers \(i, j, m \in \Nat\) with \(j + m = i\) such that \(f = (S^+)^j (\mathrm{block}_i g)\) satisfies
\[
  \mathrm{Physical}(f), \quad f \ne 0, \quad H f = E f, \quad \mathrm{Weight}_m(f), \quad S^+ f = 0,
\]
together with \(\Smax(L) - m \ge 0\), \(\mathrm{Spin}_{\Smax(L) - m}(f)\), and
\[
  \forall S \ge 0, \quad \mathrm{Spin}_S(g) \implies S = \Smax(L) - m.
\]
\end{proposition}

\begin{proof}
Since \(g \ne 0\), choose \(i \in \Nat\) with \(g_0 = \mathrm{block}_i g \ne 0\). By Lemma~\ref{lem:su2}, \(g_0\) is physical, satisfies \(H g_0 = E g_0\) and \(\mathrm{Weight}_i(g_0)\), and inherits \(\mathrm{Spin}_S(g_0)\) whenever \(\mathrm{Spin}_S(g)\). Each application of \(S^+\) lowers the down-spin weight by \(1\) (and annihilates any state of weight \(0\)), preserves \(\mathrm{Physical}\) and the eigenvalue \(E\), and preserves \(\mathrm{Spin}_S\) (as verified by commuting \(S^+\) past \(S^- S^+\) via \(S^+ S^- - S^- S^+ = 2 S^z\)). By induction on the weight \(i\), iterating \(S^+\) until the last nonzero vector yields \(j, m \in \Nat\) with \(j + m = i\) such that \(f = (S^+)^j g_0 \ne 0\) satisfies \(S^+ f = 0\) and \(\mathrm{Weight}_m(f)\).

Because \(S^+ f = 0\) and \(\mathrm{Weight}_m(f)\), the Casimir formula immediately gives \(S^2 f = (\Smax(L) - m)(\Smax(L) - m + 1) f\), i.e., \(\mathrm{Spin}_{\Smax(L) - m}(f)\). Furthermore, by Lemma~\ref{lem:su2},
\[
  0 \le \norm{S^- f}^2 = \ip{S^+ S^- f}{f}_{\R} = \ip{(S^+ S^- - S^- S^+) f}{f}_{\R} = 2(\Smax(L) - m)\norm{f}^2,
\]
and since \(\norm{f}^2 > 0\) this forces \(\Smax(L) - m \ge 0\). If \(\mathrm{Spin}_S(g)\) holds with \(S \ge 0\), then \(f\) satisfies both \(\mathrm{Spin}_S(f)\) and \(\mathrm{Spin}_{\Smax(L) - m}(f)\). Because \(f \ne 0\), \((S - T)(S + T + 1) = S(S+1) - T(T+1) = 0\) with \(T = \Smax(L) - m \ge 0\) and \(S \ge 0\), which forces \(S = T = \Smax(L) - m\).
\end{proof}

\section{Spiral upper bound}\label{sec:spiral}

This section establishes the exact ferromagnetic energy \(E_F(L) = -8 + \wL\) and proves Theorem~\ref{thm:energy} by constructing a planar spin-spiral trial state and analyzing its single-spin-toggle residual.

\subsection{Zero-mode exclusion}\label{subsec:zero-poincare}

For any finite nonempty set \(Y\) and function \(f : Y \to \C\), define its mean and variance by
\[
  \avg(f) = \frac{1}{\abs{Y}}\sum_{x \in Y} f(x),
  \qquad
  \dev(f) = \sum_{x \in Y} \abs{f(x) - \avg(f)}^2 = \sum_{x \in Y} \abs{f(x)}^2 - \abs{Y}\abs{\avg(f)}^2.
\]
On \(\mathcal W(X)\), define the single-hole constant-mode projections
\[
  (p_1 g)(x, y, D) = \avg\bigl(z \mapsto g(z, y, D)\bigr),
  \qquad
  (p_2 g)(x, y, D) = \avg\bigl(z \mapsto g(x, z, D)\bigr).
\]

\begin{lemma}[Zero-mode exclusion]\label{lem:zero-mode}
For every \(L \ge 1\) and physical \(g \in \mathcal W(X)\),
\[
  \norm{p_1 g}^2 + \norm{p_2 g}^2 \le \norm{g}^2.
\]
In particular, every normalized physical state (\(\norm{g}^2 = 1\)) places total weight at most \(1\) in the two single-hole zero modes.
\end{lemma}

\begin{proof}
Fix \(D \subseteq X\) and write \(a(x, y) = g(x, y, D)\) and \(b(y) = \avg_x a(\cdot, y)\). Antisymmetry \(a(y, x) = -a(x, y)\) implies \(\sum_{y, x} a(x, y) = 0\), hence \(\sum_y b(y) = 0\). Consequently, for each fixed \(x\), the function \(y \mapsto a(x, y) - b(y)\) has the same average as \(y \mapsto a(x, y)\). By the variance contraction \(\abs{X}\abs{\avg(h)}^2 \le \sum_y \abs{h(y)}^2\),
\[
  \sum_{y, x} \abs{\avg_z a(x, z)}^2
  \le \sum_{y, x} \abs{a(x, y) - b(y)}^2
  = \sum_{y, x} \abs{a(x, y)}^2 - \sum_{y, x} \abs{b(y)}^2.
\]
Rearranging and summing over \(D \subseteq X\) gives \(\norm{p_1 g}^2 + \norm{p_2 g}^2 \le \norm{g}^2\).
\end{proof}

To resolve the two-dimensional torus into one-dimensional rows and columns, let \(\mathrm{grid}_0(i, j) = (i, j)\) and \(\mathrm{grid}_1(i, j) = (j, i)\) on \((\Z/L\Z)^2\), with corresponding axes \(e^{(0)} = e_1\) and \(e^{(1)} = e_2\). For \(b \in \{0, 1\}\), define the total line variance of \(g\) in direction \(b\) by
\[
  V_b(g) = \sum_{D \subseteq X} \sum_{y \in X} \sum_{j \in \Z/L\Z} \dev\bigl(i \mapsto g(\mathrm{grid}_b(i, j), y, D)\bigr).
\]

\begin{lemma}[Two-hole row-variance bound]\label{lem:two-row}
For every \(L \ge 1\) and physical \(g \in \mathcal W(X)\),
\[
  \norm{g}^2 \le V_0(g) + V_1(g) + V_0(\mathrm{turn}\,g) + V_1(\mathrm{turn}\,g).
\]
\end{lemma}

\begin{proof}
For any \(f : X \to \C\), let \(m(j) = \avg_i f(i, j)\); then \(\avg(m) = \avg(f)\), and by Pythagoras along rows and then along the row averages,
\begin{align*}
  \sum_{x \in X} \abs{f(x)}^2
  &= \sum_{j, i} \abs{m(j)}^2 + \sum_j \dev\bigl(i \mapsto f(i, j)\bigr)\\
  &= L^2 \abs{\avg(f)}^2 + \sum_{j, i} \abs{m(j) - \avg(f)}^2 + \sum_j \dev\bigl(i \mapsto f(i, j)\bigr).
\end{align*}
Since \(m(j) - \avg(f) = \avg_i \bigl(f(i, j) - \avg_k f(i, k)\bigr)\), variance contraction bounds the middle term by \(\sum_i \dev(j \mapsto f(i, j))\). Summing over \((y, D)\) yields \(\norm{g}^2 \le \norm{p_1 g}^2 + V_0(g) + V_1(g)\). Adding the same inequality for \(\mathrm{turn}\,g\) (for which \(\norm{\mathrm{turn}\,g}^2 = \norm{g}^2\) and \(\norm{p_1(\mathrm{turn}\,g)}^2 = \norm{p_2 g}^2\)) and invoking Lemma~\ref{lem:zero-mode} proves the claim.
\end{proof}

Let \(\chi_1(t) = \ee^{2\pi\ii t / L}\) be the standard additive character on \(\Z/L\Z\). For \(f : \Z/L\Z \to \C\), define its discrete Fourier transform \(\widehat f(k) = \sum_{x \in \Z/L\Z} f(x)\chi_1(xk)\). Orthogonality of characters gives Parseval's identity \(\sum_k \abs{\widehat f(k)}^2 = L \sum_x \abs{f(x)}^2\) and \(\widehat{\nabla f}(k) = (\chi_1(-k) - 1)\widehat f(k)\) for \((\nabla f)(x) = f(x+1) - f(x)\). Because \(\abs{\chi_1(k) - 1}^2 = 4\sin^2(\pi k / L) \ge \wL\) for every nonzero \(k \in \Z/L\Z\) (and \(2/L \le \sin(\pi/L) \le \pi/L < 4/L\) for \(L \ge 2\)), we obtain the sharp cyclic Poincar\'e inequality:

\begin{lemma}[Cyclic Poincar\'e inequality and gap bounds]\label{lem:poincare}
For every integer \(L \ge 2\) and every \(f : \Z/L\Z \to \C\),
\begin{equation}\label{eq:poincare}
  \wL\,\dev(f) \le \sum_{x \in \Z/L\Z} \abs{f(x+1) - f(x)}^2,
  \qquad
  16 \le L^2 \wL \le 64.
\end{equation}
\end{lemma}

\begin{proof}
Replace \(f\) by \(f_0 = f - \avg(f)\), so \(\widehat{f_0}(0) = \sum_x f_0(x) = 0\) and \(\nabla f_0 = \nabla f\). By Parseval's identity,
\[
  L \sum_x \abs{f(x+1) - f(x)}^2
  = \sum_{k \ne 0} \abs{\chi_1(-k) - 1}^2 \abs{\widehat{f_0}(k)}^2
  \ge \wL \sum_k \abs{\widehat{f_0}(k)}^2
  = L\,\wL\,\dev(f).
\]
Dividing by \(L > 0\) proves the first claim; the bounds \(16 \le L^2\wL \le 64\) follow from \(2/L \le \sin(\pi/L) \le 4/L\) for \(L \ge 2\).
\end{proof}

\subsection{Exact ferromagnetic energy}\label{subsec:saturated}

\begin{proposition}[Exact saturated energy]\label{prop:saturated}
For every integer \(L \ge 2\), \(E_F(L) + 8 = \wL\).
\end{proposition}

\begin{proof}
For any physical \(g\) with \(\mathrm{Weight}_0(g)\), only \(D = \varnothing\) carries nonzero amplitude, so \(\tau_{x, x+a} D = D\) acts trivially: \((T_a g)(x, y, D) = g(x+a, y, D)\). Applying Lemma~\ref{lem:poincare} along every row and column yields \(\wL V_b(g) \le \norm{(T_{e^{(b)}} - 1) g}^2\) for \(b \in \{0, 1\}\), and likewise for \(\mathrm{turn}\,g\). Summing over \(b\) and both holes and invoking Lemma~\ref{lem:two-row} gives \(\wL \norm{g}^2 \le \kin(g)\). By Proposition~\ref{prop:spectrum}(3) and Proposition~\ref{prop:hw}, the ferromagnetic minimum \(E_F(L)\) is attained by a nonzero physical eigenstate of weight \(0\), whence \(\wL \le E_F(L) + 8\).

For the reverse inequality, set \(\chi(x) = \chi_1(x_1) = \ee^{2\pi\ii x_1 / L}\), \(f_{\mathrm{Sl}}(x, y) = \chi(x) - \chi(y)\), and define the saturated two-hole Slater determinant
\[
  g_{\mathrm{pol}}(x, y, D) = \1_{D = \varnothing}\,f_{\mathrm{Sl}}(x, y).
\]
Then \(g_{\mathrm{pol}}\) is physical, nonzero (since \(\chi(e_1) \ne 1\) for \(L \ge 2\)), and has \(\mathrm{Weight}_0(g_{\mathrm{pol}})\), hence \(\mathrm{Spin}_{\Smax(L)}(g_{\mathrm{pol}})\). Because \(\chi(e_1) + \chi(-e_1) = 2 - \wL\) and \(\chi(\pm e_2) = 1\), a direct computation gives
\[
  \sum_{a \in \{\pm e_1, \pm e_2\}} f_{\mathrm{Sl}}(x+a, y) = (4 - \wL)\chi(x) - 4\chi(y),
\]
and subtracting the same identity with \(x\) and \(y\) exchanged shows \(H g_{\mathrm{pol}} = (\wL - 8) g_{\mathrm{pol}}\). Thus \(E_F(L) \le \wL - 8\).
\end{proof}

\subsection{Spiral descent}\label{subsec:spiral-descent}

We use a long-wavelength spin twist of the type introduced by Dou\c{c}ot and Wen~\cite{Doucot1989}. With \(\chi(x) = \ee^{2\pi\ii x_1/L}\) and \(f_{\mathrm{Sl}}(x, y) = \chi(x) - \chi(y)\) as above, define the planar spin-spiral phase and trial wavefunction
\begin{equation}\label{eq:spiral-def}
  T(D) = \prod_{t \in D} \chi(t),
  \qquad
  \Psi(x, y, D) = \1_{\mathrm{Legal}(x, y, D)}\,f_{\mathrm{Sl}}(x, y)\,T(D).
\end{equation}
Physically, at each fixed hole pair \((x, y)\), the spin factor \(\sum_{D \subseteq \mathrm{occ}(x, y)} T(D)\lvert D\rangle = \bigotimes_{t \in \mathrm{occ}(x, y)} \bigl(\lvert\uparrow\rangle_t + \chi(t)\lvert\downarrow\rangle_t\bigr)\) is a product planar spiral of pitch \(2\pi/L\) along the \(x_1\)-direction.

\begin{proposition}[Spiral state and single orthogonal descent step]\label{prop:spiral}
Let \(L \ge 4\) (all norm and orthogonality identities hold for \(L \ge 2\), and the residual and kinetic bounds hold for \(L \ge 3\)). Set \(R = (H - E_F(L))\Psi\) and \(\Phi = \Psi - \frac{1}{16} R\). Then:
\begin{enumerate}
  \item \(\mathrm{Physical}(\Psi)\), \(\norm{\Psi}^2 = 2^{L^2 - 2} \cdot 2 L^4\), and \(E(\Psi) = E_F(L)\norm{\Psi}^2\).
  \item For every \(x, y \in X\), the residual \(R\) is fiberwise orthogonal to both the spiral texture and \(\Psi\):
  \[
    \sum_{D \subseteq X} R(x, y, D)\,\overline{T(D)} = 0,
    \qquad
    \sum_{D \subseteq X} R(x, y, D)\,\overline{\Psi(x, y, D)} = 0.
  \]
  \item The residual obeys \(\wL \norm{\Psi}^2 \le 8 \norm{R}^2\).
  \item \(\mathrm{Physical}(\Phi)\), \(\norm{\Phi}^2 = \norm{\Psi}^2 + \norm{R}^2 / 256 > 0\), and
  \[
    \kin(\Phi) \le \left(1 - \frac{1}{128}\right)\wL\,\norm{\Phi}^2.
  \]
\end{enumerate}
\end{proposition}

\begin{proof}
Since \(f_{\mathrm{Sl}}(y, x) = -f_{\mathrm{Sl}}(x, y)\), \(\Psi\) is physical. Because \(\abs{T(D)}^2 = 1\) and \(\abs{\mathcal P(\mathrm{occ}(x, y))} = 2^{L^2 - 2}\) for \(x \ne y\), the fiber squared norm is \(\sum_D \abs{\Psi(x, y, D)}^2 = 2^{L^2 - 2}\abs{f_{\mathrm{Sl}}(x, y)}^2\) (which also holds at \(x = y\) since \(f_{\mathrm{Sl}}(x, x) = 0\)). Using \(\sum_{x \in X} \chi(x) = 0\) for \(L \ge 2\), we get \(\sum_x \abs{f_{\mathrm{Sl}}(x, y)}^2 = 2 L^2\) for each \(y\), so \(\norm{\Psi}^2 = 2^{L^2 - 2} \cdot 2 L^4\).

To compute \(H\Psi\), observe that whenever \(x \notin D\) and \(x + a \in D\), swapping \(x\) and \(x + a\) replaces \(x + a\) by \(x\) in \(D\), so \(T(\tau_{x, x+a} D) = \chi(x)\chi(x+a)^{-1} T(D) = \chi(-a) T(D)\). Therefore, on every legal \((x, y, D)\),
\[
  (T_a \Psi)(x, y, D) = b_a(x, y, D)\,T(D),
  \qquad
  b_a(x, y, D) = \begin{cases}
    f_{\mathrm{Sl}}(x+a, y)\,\chi(-a) & \text{if } x + a \in D,\\
    f_{\mathrm{Sl}}(x+a, y) & \text{if } x + a \notin D,
  \end{cases}
\]
which remains valid even when \(x + a = y\) because \(f_{\mathrm{Sl}}(y, y) = 0\). Writing \(\Lambda(x, y, D) = \sum_{a \in \{\pm e_1, \pm e_2\}} b_a(x, y, D)\), we obtain
\begin{equation}\label{eq:spiral-H}
  (H\Psi)(x, y, D) = \bigl(\Lambda(y, x, D) - \Lambda(x, y, D)\bigr) T(D)
  \qquad (\mathrm{Legal}(x, y, D)).
\end{equation}
For \(x \ne y\) and any nonzero step \(a\) with \(x + a \ne y\), toggling the single bit \(x + a \in D\) is a bijection on \(\mathcal P(\mathrm{occ}(x, y))\), so averaging \(b_a(x, y, D)\) over \(D \subseteq \mathrm{occ}(x, y)\) yields
\[
  \frac{1}{2^{L^2 - 2}} \sum_{D \subseteq \mathrm{occ}(x, y)} b_a(x, y, D)
  = \frac{1 + \chi(-a)}{2}\,f_{\mathrm{Sl}}(x + a, y) =: O_a(x, y),
\]
which holds trivially also when \(x + a = y\). Pairing opposite steps gives
\[
  O_a(x, y) + O_{-a}(x, y) = \frac{\chi(a) + \chi(-a) + 2}{2}\,f_{\mathrm{Sl}}(x, y).
\]
Summing over \(a = e_1\) (where \(\chi(e_1) + \chi(-e_1) = 2 - \wL\)) and \(a = e_2\) (where \(\chi(\pm e_2) = 1\)) yields
\[
  \sum_{D \subseteq \mathrm{occ}(x, y)} \Lambda(x, y, D)
  = 2^{L^2 - 2}\!\left(4 - \frac{\wL}{2}\right) f_{\mathrm{Sl}}(x, y).
\]
Using~\eqref{eq:spiral-H}, \(T(D)\overline{T(D)} = 1\), \(\mathrm{occ}(x, y) = \mathrm{occ}(y, x)\), and \(f_{\mathrm{Sl}}(y, x) = -f_{\mathrm{Sl}}(x, y)\), we obtain
\[
  \sum_{D \subseteq X} (H\Psi)(x, y, D)\,\overline{T(D)}
  = 2^{L^2 - 2}(\wL - 8)\,f_{\mathrm{Sl}}(x, y)
  = E_F(L)\sum_{D \subseteq X} \Psi(x, y, D)\,\overline{T(D)},
\]
where the last equality uses Proposition~\ref{prop:saturated} (and both sides vanish at \(x = y\)). This proves the first orthogonality identity in~(2); multiplying by \(\overline{f_{\mathrm{Sl}}(x, y)}\) proves the second, and summing the real part over \((x, y)\) gives \(E(\Psi) = E_F(L)\norm{\Psi}^2\), completing~(1) and~(2).

For part~(3), let \(e = E_F(L)\) (in fact the bound holds for every \(e \in \R\)) and set \(r_e(x, y, D) = \Lambda(y, x, D) - \Lambda(x, y, D) - e f_{\mathrm{Sl}}(x, y)\), so \(\abs{R(x, y, D)}^2 = \abs{r_e(x, y, D)}^2\) on legal \((x, y, D)\). Suppose \(x_2 \ne y_2\), and let \(z = x + e_1 \in \mathrm{occ}(x, y)\). Observe how the involution \(\mathrm{toggle}_z\) acts on each term of \(r_e(x, y, D)\):
\begin{itemize}
  \item vertical hops carry \(\chi(\pm e_2) = 1\), so \(b_{\pm e_2}\) is independent of \(D\);
  \item the horizontal neighbors \(y \pm e_1\) lie on row \(y_2 \ne x_2\), so neither equals \(z\), hence \(\Lambda(y, x, \mathrm{toggle}_z D) = \Lambda(y, x, D)\);
  \item because \(L \ge 3\), \(x - e_1 \ne x + e_1 = z\), so \(b_{-e_1}(x, y, \mathrm{toggle}_z D) = b_{-e_1}(x, y, D)\).
\end{itemize}
Thus toggling \(z\) changes \emph{only} the rightward hop \(b_{e_1}(x, y, D)\), giving
\[
  \abs{r_e(x, y, \mathrm{toggle}_z D) - r_e(x, y, D)}^2
  = \abs{\chi(-e_1) - 1}^2\,\abs{f_{\mathrm{Sl}}(x + e_1, y)}^2
  = \wL\,\abs{f_{\mathrm{Sl}}(x + e_1, y)}^2.
\]
Using \(\abs{a - b}^2 \le 2(\abs{a}^2 + \abs{b}^2)\) and summing over the bijection \(\mathrm{toggle}_z\) on \(\mathcal P(\mathrm{occ}(x, y))\) gives
\[
  \wL \sum_D \abs{\Psi(x + e_1, y, D)}^2
  = 2^{L^2 - 2}\,\wL\,\abs{f_{\mathrm{Sl}}(x + e_1, y)}^2
  \le 4 \sum_D \abs{R(x, y, D)}^2
  \qquad (x_2 \ne y_2).
\]
If instead \(x_2 = y_2\), then \((x + e_2)_2 \ne y_2\) (since \(L \ge 3\)) and \(\abs{f_{\mathrm{Sl}}(x + e_2 + e_1, y)}^2 = \abs{f_{\mathrm{Sl}}(x + e_1, y)}^2\) because \(\chi\) is independent of the second coordinate. Consequently, for \emph{every} pair \((x, y) \in X^2\),
\[
  \wL \sum_D \abs{\Psi(x + e_1, y, D)}^2
  \le 4 \left(\sum_D \abs{R(x, y, D)}^2 + \sum_D \abs{R(x + e_2, y, D)}^2\right).
\]
Summing over all \(x, y \in X\) and using translation invariance of the \(x\)-sum gives \(\wL \norm{\Psi}^2 \le 8\norm{R}^2\).

For part~(4), \(\Phi = \Psi - \frac{1}{16} R\) is physical, and \(\ip{\Psi}{R}_{\R} = 0\) (by~(2)) implies
\[
  \norm{\Phi}^2 = \norm{\Psi}^2 + \frac{1}{256}\norm{R}^2 > 0,
  \qquad
  \ip{H\Psi}{R}_{\R} = \ip{R + E_F(L)\Psi}{R}_{\R} = \norm{R}^2.
\]
Expanding \(\kin(\Phi) = E(\Phi) + 8\norm{\Phi}^2\) and using \(E(\Psi) + 8\norm{\Psi}^2 = \wL \norm{\Psi}^2\) together with \(\kin(R) = E(R) + 8\norm{R}^2 \le 16\norm{R}^2\) (Proposition~\ref{prop:spectrum}(1)), we find
\[
  \kin(\Phi)
  = \wL\norm{\Psi}^2 - \frac{1}{8}\norm{R}^2 + \frac{1}{256}\kin(R)
  \le \wL\norm{\Psi}^2 - \frac{1}{16}\norm{R}^2.
\]
Finally, part~(3) gives \(\frac{1}{128}\wL \norm{\Psi}^2 \le \frac{1}{16}\norm{R}^2\), while \((1 - \frac{1}{128})\frac{\wL}{256}\norm{R}^2 \ge 0\), so
\[
  \kin(\Phi)
  \le \left(1 - \frac{1}{128}\right)\wL\norm{\Psi}^2
  \le \left(1 - \frac{1}{128}\right)\wL\left(\norm{\Psi}^2 + \frac{1}{256}\norm{R}^2\right)
  = \left(1 - \frac{1}{128}\right)\wL\norm{\Phi}^2.\qedhere
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:energy}]
Let \(L \ge 4\). Proposition~\ref{prop:saturated} gives \(E_F(L) + 8 = \wL\), and Proposition~\ref{prop:spectrum}(1)--(2) gives \(0 \le E_0(L) + 8\). By Proposition~\ref{prop:spiral}(4) and the variational principle,
\[
  \bigl(E_0(L) + 8\bigr)\norm{\Phi}^2 \le \kin(\Phi) \le \left(1 - \frac{1}{128}\right)\wL\norm{\Phi}^2.
\]
Dividing by \(\norm{\Phi}^2 > 0\) yields \(E_0(L) + 8 \le (1 - 1/128)\wL = (1 - 1/128)(E_F(L) + 8)\), hence \(\wL / 128 \le E_F(L) - E_0(L) \le \wL\). Multiplying by \(L^2\) and applying \(16 \le L^2 \wL \le 64\) from Lemma~\ref{lem:poincare} gives \(1/8 \le (E_F(L) - E_0(L)) L^2 \le 64\).
\end{proof}

\section{Spin-restoring paths}\label{sec:paths}

The core obstacle to proving Theorem~\ref{thm:pauli} is that a single hole hop along a row drags any down spin it crosses, changing the spin configuration \(D\). In this section we fix the second hole coordinate \(y \in X\) and a lattice direction, and analyze a single-vacancy wavefunction \(F : X \times 2^X \to \C\) (eventually \(F(x, D) = g(x, y, D)\)). Define the bond cost and summed edge cost
\[
  e_F(a, b; D) = \abs{F(b, \tau_{ab} D) - F(a, D)}^2,
  \qquad
  E_F(a, b) = \sum_{D \subseteq X} e_F(a, b; D).
\]
Reindexing by the involution \(\tau_{ab}\) immediately shows \(E_F(b, a) = E_F(a, b)\).

\subsection{Plaquette exchange}\label{subsec:plaquette}

Consider four pairwise distinct sites \((h, a, b, c)\) forming a unit square (with \(h\) and \(c\) on an auxiliary row adjacent to \(a\) and \(b\) on the main row). Let
\[
  \pi_{h,a,b,c} = \tau_{ch}\tau_{bc}\tau_{ab}\tau_{ha}
\]
be the spin permutation produced by moving the vacancy around the closed plaquette \(h \to a \to b \to c \to h\), and define the loop, swap, and paired-step costs
\begin{align*}
  \mathrm{loop}_F(h, a, b, c; D) &= \abs{F(h, \pi_{h,a,b,c} D) - F(h, D)}^2,\\
  \mathrm{swap}_F(h, a, b; D) &= \abs{F(h, \tau_{ab} D) - F(h, D)}^2,\\
  \mathrm{paired}_F(h, a, b, c; D) &= \abs{F(c, \tau_{hc}\tau_{ab} D) - F(h, D)}^2.
\end{align*}

\begin{lemma}[Plaquette paired-step bound]\label{lem:plaquette}
For any pairwise distinct sites \(h, a, b, c \in X\) and any \(F : X \times 2^X \to \C\),
\begin{equation}\label{eq:paired-sum}
  \sum_{D \subseteq X} \mathrm{paired}_F(h, a, b, c; D)
  \le 18\bigl(E_F(a, h) + E_F(a, b) + E_F(b, c) + E_F(h, c)\bigr).
\end{equation}
\end{lemma}

\begin{proof}
A direct check on \(\{h, a, b, c\}\) shows that \(\pi_{h,a,b,c}\) fixes \(h\) and acts as the three-cycle \(\tau_{ab}\tau_{ac}\) on \(\{a, b, c\}\). Because spins are binary (\(t \in D\) or \(t \notin D\)), we claim that for every \(D \subseteq X\),
\begin{equation}\label{eq:swap-loops}
  \mathrm{swap}_F(h, a, b; D)
  \le \mathrm{loop}_F(h, a, b, c; D) + \mathrm{loop}_F(h, a, b, c; \tau_{ab} D).
\end{equation}
Indeed, if \(a\) and \(b\) carry the same spin in \(D\), then \(\tau_{ab} D = D\) and the left side vanishes. If they differ, then \(c\) matches either \(a\) or \(b\): when \(c\) matches \(a\) in \(D\), \(\tau_{ac} D = D\) so \(\pi_{h,a,b,c} D = \tau_{ab} D\); when \(c\) matches \(b\) in \(D\), \(c\) matches \(a\) in \(\tau_{ab} D\), so \(\pi_{h,a,b,c}(\tau_{ab} D) = \tau_{ab}^2 D = D\), proving~\eqref{eq:swap-loops}.

Applying \(\abs{u - w}^2 \le 2(\abs{u - v}^2 + \abs{v - w}^2)\) twice around the four steps of the plaquette loop bounds \(\mathrm{loop}_F(h, a, b, c; D)\) by \(4\) times the sum of the four bond costs along the loop; summing over \(D\) and using bijectivity of each \(\tau\) yields
\[
  \sum_{D} \mathrm{loop}_F(h, a, b, c; D)
  \le 4\bigl(E_F(a, h) + E_F(a, b) + E_F(b, c) + E_F(h, c)\bigr).
\]
Using \(\mathrm{paired}_F(h, a, b, c; D) \le 2\bigl(e_F(h, c; \tau_{ab} D) + \mathrm{swap}_F(h, a, b; D)\bigr)\), summing over \(D\), applying~\eqref{eq:swap-loops}, and reindexing by \(\tau_{ab}\) gives
\begin{align*}
  \sum_D \mathrm{paired}_F(h, a, b, c; D)
  &\le 2 E_F(h, c) + 4 \sum_D \mathrm{loop}_F(h, a, b, c; D)\\
  &\le 18\bigl(E_F(a, h) + E_F(a, b) + E_F(b, c) + E_F(h, c)\bigr).\qedhere
\end{align*}
\end{proof}

\subsection{Two-row restoring paths}\label{subsec:paths}

A \emph{strip} \(t = (u, v)\) of length \(L\) in \(X\) consists of two injective maps \(u, v : \Z/L\Z \to X\) with disjoint ranges (\(u_i \ne v_j\) for all \(i, j\)). For any injective \(u : \Z/L\Z \to X\) and \(i \in \Z/L\Z\), define the \(k\)-step \emph{slide} permutation \(P_k = \mathrm{slide}(u, i, k) \in \mathrm{Sym}(X)\) recursively by \(P_0 = \mathrm{id}\) and
\[
  P_{k+1} = \tau_{u(i+k),\,u(i+k+1)} \circ P_k.
\]
Inductively, \(P_k(u_i) = u_{i+k}\), \(P_k\) fixes every site outside the range of \(u\), and for \(k < n < L\), \(P_k(u_{i+n}) = u_{i+n}\). Moreover, every \(j \ne i\) satisfies \(P_k(u_j) \in \{u_j, u_{j-1}\}\) for \(k < L\): sliding the vacancy rightward shifts each intervening spin at most one step leftward. In particular, if \(k + 1 < L\) and both endpoints hold up spins (\(u_i \notin D\) and \(u_{i+k+1} \notin D\)), then the final swap exchanges two up spins and leaves the set \(D\) unchanged:
\begin{equation}\label{eq:slide-last}
  P_{k+1} D = P_k D.
\end{equation}

On a strip \(t = (u, v)\), define the local strip charge at \((i, D) \in (\Z/L\Z) \times 2^X\) and its total bill by
\begin{align*}
  G_t(i, D)
    &= e_F(u_i, u_{i+1}; D) + e_F(u_i, v_i; D) + e_F(v_i, v_{i+1}; D)
       + \mathrm{paired}_F(v_i, u_i, u_{i+1}, v_{i+1}; D),\\
  \cB_t(F) &= \sum_{i \in \Z/L\Z} \sum_{D \subseteq X} G_t(i, D).
\end{align*}
Given a permutation \(p \in \mathrm{Sym}(X)\) and \(j \in \Z/L\Z\), we write \(\mathrm{FixOff}(u, j, p)\) if \(p(u_s) = u_s\) for all \(s \ne j\). We say that nonnegative weights \(W, W' : (\Z/L\Z) \times 2^X \to \R_{\ge 0}\) satisfy the \emph{covering condition} \(\mathrm{Covers}(u, n, W, W')\) if whenever \(W(i, D) > 0\):
\begin{enumerate}
  \item \(u_i \notin D\) and \(u_{i+n} \notin D\);
  \item for all integers \(0 \le k, l \le n\) and every permutation \(p \in \mathrm{Sym}(X)\) with \(\mathrm{FixOff}(u, i+n, p)\),
  \[
    W(i, D) \le W'\bigl(i + k,\, (p \circ \mathrm{slide}(u, i, l)) D\bigr).
  \]
\end{enumerate}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,line cap=round,line join=round]
% =========================================================================
% PANEL (a): Two-row spin-restoring path (Prop. 5.2)
% Box x in [0.05, 7.55], y in [0.20, 5.45]
% =========================================================================
\node[anchor=north west,font=\footnotesize\bfseries,text=linknavy,inner sep=0pt]
  at (0.05,5.82) {(a) Two-row spin-restoring path (Prop.~\ref{prop:long-jump})};

\begin{scope}
  \clip (0.05,0.20) rectangle (7.55,5.45);
  \fill[white] (0.05,0.20) rectangle (7.55,5.45);

  % Main row u (y = 2.40) and auxiliary row v (y = 3.74)
  \pgfmathsetmacro{\ux}{0.88}
  \pgfmathsetmacro{\dx}{1.34}
  \pgfmathsetmacro{\yu}{2.40}
  \pgfmathsetmacro{\yv}{3.74}

  % Subtle highlighted plaquette at column k = 1 -> 2
  \fill[certfill!90] ({\ux+1*\dx},\yu) rectangle ({\ux+2*\dx},\yv);
  \draw[certamber!80,line width=0.8pt] ({\ux+1*\dx},\yu) rectangle ({\ux+2*\dx},\yv);
  \node[font=\fontsize{4.9pt}{6.0pt}\selectfont\bfseries,text=certamber,align=center]
    at ({\ux+1.5*\dx},{0.5*(\yu+\yv)}) {plaquette\\[-0.5pt]swap\\[-0.5pt]\(\tau_{u_{i+k},u_{i+k+1}}\)};

  % Grid edges between rows u and v
  \foreach \k in {0,1,2,3,4} {
    \draw[subgray!45,line width=0.65pt] ({\ux+\k*\dx},\yu) -- ({\ux+\k*\dx},\yv);
  }
  \draw[subgray!55,line width=0.7pt] ({\ux},\yu) -- ({\ux+4*\dx},\yu);
  \draw[subgray!55,line width=0.7pt] ({\ux},\yv) -- ({\ux+4*\dx},\yv);

  % 1. Main walk A_0 -> A_n along bottom of u
  \draw[holeblue,line width=1.35pt,->] ({\ux+0.12},{\yu-0.38}) -- ({\ux+4*\dx-0.12},{\yu-0.38});
  \node[font=\fontsize{5.8pt}{6.8pt}\selectfont\bfseries,text=holeblue,below=1pt]
    at ({\ux+2*\dx},{\yu-0.38}) {1.\ Main slide \(A_0 \to A_n\): \((u_{i+k}, P_k D)\)};

  % 2. Vertical cross T_* at column i+n (right)
  \draw[spiralteal,line width=1.2pt,->] ({\ux+4*\dx+0.28},{\yu+0.12}) -- ({\ux+4*\dx+0.28},{\yv-0.12});
  \node[font=\fontsize{5.6pt}{6.4pt}\selectfont\bfseries,text=spiralteal,right=2pt]
    at ({\ux+4*\dx+0.28},{0.5*(\yu+\yv)+0.16}) {2.\ \(T_*\)};

  % 3. Paired return C_n -> C_0 = B_0 along v (upper lane)
  \draw[certamber,line width=1.35pt,<-] ({\ux+0.12},{\yv+0.36}) -- ({\ux+4*\dx-0.12},{\yv+0.36});
  \node[font=\fontsize{5.8pt}{6.8pt}\selectfont\bfseries,text=certamber,above=1pt]
    at ({\ux+2*\dx},{\yv+0.38}) {3.\ Paired undo \(C_n \to C_0 = B_0\): \((v_{i+k}, U_k P_k D)\)};

  % 4. Auxiliary return B_0 -> B_n along v (lower dashed lane)
  \draw[paulired,densely dashed,line width=1.15pt,->] ({\ux+0.14},{\yv+0.14}) -- ({\ux+4*\dx-0.14},{\yv+0.14});
  \node[font=\fontsize{5.5pt}{6.4pt}\selectfont,text=paulired,align=center]
    at (3.80,5.12) {4.\ Pure \(v\)-walk \(B_0 \to B_n\): \((v_{i+k}, U_k D)\);\quad 5.\ \(T_*\) to \((u_{i+n}, D)\)};

  % 5. Final vertical cross back down (shifted slightly left of column i+n)
  \draw[paulired,densely dashed,line width=1.1pt,->] ({\ux+4*\dx-0.22},{\yv-0.14}) -- ({\ux+4*\dx-0.22},{\yu+0.14});

  % Sites on u and v
  \foreach \k in {0,1,2,3,4} {
    \fill[white] ({\ux+\k*\dx},\yu) circle (3.1pt);
    \draw[linknavy,line width=0.85pt] ({\ux+\k*\dx},\yu) circle (3.1pt);
    \fill[white] ({\ux+\k*\dx},\yv) circle (2.8pt);
    \draw[subgray!85,line width=0.8pt] ({\ux+\k*\dx},\yv) circle (2.8pt);
  }
  \fill[holeblue] (\ux,\yu) circle (3.3pt);
  \fill[holeblue] ({\ux+4*\dx},\yu) circle (3.3pt);

  % Row and site labels (cleanly clear of arrows)
  \node[font=\fontsize{6.1pt}{7pt}\selectfont\bfseries,text=linknavy,left=5pt] at (\ux,\yu) {\(u\)};
  \node[font=\fontsize{6.1pt}{7pt}\selectfont\bfseries,text=subgray,left=5pt] at (\ux,\yv) {\(v\)};
  \node[font=\fontsize{5.8pt}{6.5pt}\selectfont,text=holeblue,above left=1pt and 1pt] at (\ux,\yu) {\(u_i\)};
  \node[font=\fontsize{5.7pt}{6.5pt}\selectfont,text=linknavy,below=2pt] at ({\ux+1*\dx},{\yu+0.02}) {\(u_{i+k}\)};
  \node[font=\fontsize{5.7pt}{6.5pt}\selectfont,text=linknavy,below=2pt] at ({\ux+2*\dx},{\yu+0.02}) {\(u_{i+k+1}\)};
  \node[font=\fontsize{5.8pt}{6.5pt}\selectfont,text=holeblue,below=2pt] at ({\ux+4*\dx},{\yu+0.02}) {\(u_{i+n}\)};

  % Bottom summary box (well inside [0.05, 7.55], cleanly below step 1 label)
  \node[anchor=south,fill=slatefill,draw=linknavy!40,rounded corners=1.5pt,
        inner sep=2.5pt,font=\fontsize{5.4pt}{6.4pt}\selectfont,align=left,text=linknavy,
        text width=7.0cm]
    at (3.80,0.34)
    {Endpoints \(u_i, u_{i+n} \notin D\): exact spin configuration \(D\) restored at \(u_{i+n}\).\\
     Summing \(0 \le n < L\) at arrival removes any \(\log L\) factor (Prop.~\ref{prop:scale-sum}).};
\end{scope}
\draw[subgray!70,line width=0.65pt] (0.05,0.20) rectangle (7.55,5.45);

% =========================================================================
% PANEL (b): Adaptive radius R_A(x), tent kernel, and exceptional set B(A)
% Box x in [7.95, 15.40], y in [0.20, 5.45]
% =========================================================================
\node[anchor=north west,font=\footnotesize\bfseries,text=linknavy,inner sep=0pt]
  at (7.95,5.82) {(b) Tent smoothing \(v\) and primitive \(q\) (Sec.~\ref{sec:sharp})};

\begin{scope}
  \clip (7.95,0.20) rectangle (15.40,5.45);
  \fill[white] (7.95,0.20) rectangle (15.40,5.45);

  % Cyclic row axis at y = 2.02
  \pgfmathsetmacro{\rx}{8.45}
  \pgfmathsetmacro{\ry}{2.02}
  \pgfmathsetmacro{\rstep}{0.64}

  % Exceptional zone B(A) shaded around down-spin cluster (sites 4..7)
  \fill[paulibloom] ({\rx+3.45*\rstep},1.50) rectangle ({\rx+7.55*\rstep},4.85);
  \draw[paulired!60,densely dashed,line width=0.65pt]
    ({\rx+3.45*\rstep},1.50) -- ({\rx+3.45*\rstep},4.85)
    ({\rx+7.55*\rstep},1.50) -- ({\rx+7.55*\rstep},4.85);
  \node[font=\fontsize{5.9pt}{6.8pt}\selectfont\bfseries,text=paulired,align=center,
        fill=white,fill opacity=0.92,text opacity=1,inner sep=1.2pt,rounded corners=1pt]
    at ({\rx+5.5*\rstep},4.55) {Exceptional set \(B(A)\) (\(\abs{B(A)} \le 4096\abs{A}\))};

  % Good regions shaded softly in teal
  \fill[spiralfill!75] ({\rx-0.30*\rstep},1.50) rectangle ({\rx+3.45*\rstep},3.12);
  \fill[spiralfill!75] ({\rx+7.55*\rstep},1.50) rectangle ({\rx+10.45*\rstep},3.12);

  % Tent kernel profile centered at x = 5.5 with radius R_A(x) spanning [3.5, 7.5] inside B(A)
  \fill[holeblue!18]
    ({\rx+3.5*\rstep},\ry) -- ({\rx+5.5*\rstep},3.76) -- ({\rx+7.5*\rstep},\ry) -- cycle;
  \draw[holeblue,line width=1.15pt]
    ({\rx+3.5*\rstep},\ry) -- ({\rx+5.5*\rstep},3.76) -- ({\rx+7.5*\rstep},\ry);
  \draw[holeblue,<->,line width=0.7pt]
    ({\rx+5.5*\rstep},2.28) -- ({\rx+7.5*\rstep},2.28);
  \node[font=\fontsize{5.4pt}{6.2pt}\selectfont\bfseries,text=holeblue,above=0.5pt,
        fill=white,fill opacity=0.82,text opacity=1,inner sep=0.6pt,rounded corners=0.8pt]
    at ({\rx+6.32*\rstep},2.34) {\(R_A(x)\)};
  \node[font=\fontsize{5.4pt}{6.4pt}\selectfont,text=holeblue,anchor=west,align=left,
        fill=white,fill opacity=0.92,text opacity=1,inner sep=1pt]
    at (8.10,3.88) {Envelope \((R_A(x){-}d)_+\)\\[-0.5pt]\textit{(zero weight on \(A\))}};
  \draw[holeblue,->,line width=0.55pt] (10.35,3.72) -- ({\rx+4.75*\rstep},3.20);

  % Row line
  \draw[subgray!75,line width=0.8pt] ({\rx-0.30*\rstep},\ry) -- ({\rx+10.45*\rstep},\ry);

  % Sites: down spins at k = 5, 6 (red squares); up spins elsewhere (teal circles)
  \foreach \k in {0,1,2,3,4,5,6,7,8,9,10} {
    \pgfmathsetmacro{\sx}{\rx+\k*\rstep}
    \ifnum\k=5
      \fill[paulired] ({\sx-0.085},{\ry-0.085}) rectangle ({\sx+0.085},{\ry+0.085});
    \else\ifnum\k=6
      \fill[paulired] ({\sx-0.085},{\ry-0.085}) rectangle ({\sx+0.085},{\ry+0.085});
    \else
      \fill[spiralteal] (\sx,\ry) circle (2.5pt);
    \fi\fi
  }
  \node[font=\fontsize{5.7pt}{6.5pt}\selectfont\bfseries,text=paulired,below=3pt]
    at ({\rx+5.5*\rstep},\ry) {down spins \(A\)};

  % Good edge annotations cleanly inside the teal panels
  \node[font=\fontsize{5.5pt}{6.5pt}\selectfont\bfseries,text=spiralteal,align=center]
    at ({\rx+1.25*\rstep},2.66) {Good (\(x \notin B(A)\))\\[-0.5pt]\(R_A = 1,\ v = f\)};
  \node[font=\fontsize{5.5pt}{6.5pt}\selectfont\bfseries,text=spiralteal,align=center]
    at ({\rx+9.25*\rstep},2.66) {\(R_A = 1\)\\[-0.5pt]\(\nabla v = \nabla f\)};

  % Bottom summary box for periodic primitive q (well inside [7.95, 15.40])
  \node[anchor=south,fill=slatefill,draw=linknavy!40,rounded corners=1.5pt,
        inner sep=2.4pt,font=\fontsize{5.1pt}{6.2pt}\selectfont,align=left,text=linknavy,
        text width=7.0cm]
    at (11.675,0.34)
    {Primitive \(q\) of centered \(h = \1_{B(A)}\nabla v\) gives \(\nabla(v{-}q) = d_0{-}\avg(d_0)\).\\
     Poincar\'e: \(\wL\dev(v - q) \le \sum_{i \notin B(A)} e_F(u_i, u_{i+1}; D)\) (coeff.\ \(1\)).};
\end{scope}
\draw[subgray!70,line width=0.65pt] (7.95,0.20) rectangle (15.40,5.45);
\end{tikzpicture}
\caption{Geometric mechanisms of the sharp Pauli lower bound. \textbf{(a)}~Given a main row \(u\) and adjacent auxiliary row \(v\) with up spins at \(u_i\) and \(u_{i+n}\), telescoping through the five segments \(A_0 \to A_n \to C_n \to C_0 = B_0 \to B_n \to (u_{i+n}, D)\) compares \(F(u_{i+n}, D)\) with \(F(u_i, D)\) at the exact same spin configuration \(D\), using single-plaquette swaps \(\tau_{u_{i+k}, u_{i+k+1}}\) along \(C_n \to C_0\) (with a plain \(v\)-step at the last offset). \textbf{(b)}~Schematic (horizontally compressed) illustration along a cyclic row with down-spin set \(A\): sites outside \(B(A)\) have \(R_A = 1\) so the tent interpolant \(v\) reproduces the true hopping differences verbatim; the blue triangle shows the unmasked envelope \((R_A(x) - d(x, j))_+\) (actual weights \(a_x(j)\) vanish on \(A\)), and subtracting the periodic primitive \(q\) of the centered exceptional gradient preserves exact coefficient \(1\) in the cyclic Poincar\'e inequality.}
\label{fig:mechanism}
\end{figure}

\begin{proposition}[Weighted spin-restoring comparison]\label{prop:long-jump}
Let \(L \ge 1\), let \(t = (u, v)\) be a strip in \(X\), let \(0 \le n < L\), and suppose \(\mathrm{Covers}(u, n, W, W')\). Then for every \(F : X \times 2^X \to \C\),
\begin{equation}\label{eq:long-jump}
  \sum_{i, D} W(i, D)\,\abs{F(u_{i+n}, D) - F(u_i, D)}^2
  \le 100 (n + 1)^2 \sum_{i, D} W'(i, D)\,G_t(i, D).
\end{equation}
\end{proposition}

\begin{proof}
Write \(P_k = \mathrm{slide}(u, i, k)\), \(Q_k = \mathrm{slide}(v, i, k)\), \(T_* = \tau_{u(i+n),\,v(i+n)}\), \(U_k = Q_k Q_n^{-1} T_*\), and \(M_k = U_k P_k\). Notice that \(U_n = T_*\), \(U_{k+1} = \tau_{v(i+k),\,v(i+k+1)} U_k\), and \(\mathrm{FixOff}(u, i+n, U_k)\) holds for every \(k\) because \(Q_k, Q_n^{-1}\) act solely on \(v\) and \(T_*\) moves only \(u_{i+n}\) on the main row. Consequently, whenever \(k + 1 < n\), \(U_k\) commutes with \(\tau_{u(i+k),\,u(i+k+1)}\), so
\[
  M_{k+1} = \tau_{v(i+k),\,v(i+k+1)}\,\tau_{u(i+k),\,u(i+k+1)}\,M_k
  \qquad (k + 1 < n).
\]
At the final step \(k = n - 1\), whenever \(u_i, u_{i+n} \notin D\), identity~\eqref{eq:slide-last} gives \(P_n D = P_{n-1} D\), so
\[
  M_n D = \tau_{v(i+n-1),\,v(i+n)}\,M_{n-1} D.
\]

Introduce the five stages illustrated in Figure~\ref{fig:mechanism}(a), writing \(z = (i, D)\):
\begin{align*}
  A_k(z) &= F\bigl(u_{i+k},\, P_k D\bigr), &
  B_k(z) &= F\bigl(v_{i+k},\, U_k D\bigr), &
  C_k(z) &= F\bigl(v_{i+k},\, M_k D\bigr),
\end{align*}
together with the endpoints \(E_0(z) = A_0(z) = F(u_i, D)\) and \(E_n(z) = F(u_{i+n}, D)\). Note that \(C_0 = B_0\) (since \(P_0 = \mathrm{id}\)). For each step along any segment, the transition map
\[
  (i, D) \longmapsto \bigl(i + k,\, (p_i \circ \mathrm{slide}(u, i, l)) D\bigr)
\]
is a bijection on \((\Z/L\Z) \times 2^X\), with inverse \((j, E) \mapsto (j - k, (p_{j-k} \circ \mathrm{slide}(u, j-k, l))^{-1} E)\). Writing \(\|f - g\|_W^2 = \sum_z W(z)\abs{f(z) - g(z)}^2\) and \(\mathcal G = \sum_z W'(z) G_t(z)\), the covering condition \(\mathrm{Covers}(u, n, W, W')\) bounds each single step by \(\mathcal G\), and Cauchy--Schwarz along an \(n\)-step chain yields:
\begin{itemize}
  \item Main walk (\(p = \mathrm{id}\), \(l = k\)): \(\norm{A_n - E_0}_W^2 \le n^2 \mathcal G\).
  \item Vertical step at \(i + n\) (\(p = \mathrm{id}\), \(l = n\)): \(\norm{C_n - A_n}_W^2 \le \mathcal G\).
  \item Paired dual walk (\(p_i = U_k\), \(l = k\)): each step \(k < n - 1\) uses \(\mathrm{paired}_F \le G_t\) and step \(k = n - 1\) uses \(e_F(v, v') \le G_t\) (via~\eqref{eq:slide-last}), giving \(\norm{C_n - B_0}_W^2 \le n^2 \mathcal G\).
  \item Pure auxiliary walk (\(p_i = U_k\), \(l = 0\)): \(\norm{B_n - B_0}_W^2 \le n^2 \mathcal G\).
  \item Final vertical step (\(p = \mathrm{id}\), \(l = 0\)): \(\norm{B_n - E_n}_W^2 \le \mathcal G\).
\end{itemize}
Chaining \(\norm{f - h}_W^2 \le 2(\norm{f - g}_W^2 + \norm{g - h}_W^2)\) through \(E_n \to B_n \to B_0 \to C_n \to A_n \to E_0\) produces
\[
  \norm{E_n - E_0}_W^2
  \le (16 n^2 + 12)\mathcal G
  \le 100 (n + 1)^2 \mathcal G.\qedhere
\]
\end{proof}

\subsection{Scale summation}\label{subsec:scale-sum}

On the cycle \(\Z/L\Z\), let \(d(x, y) = \min\{(x - y) \bmod L,\, (y - x) \bmod L\}\) be the cyclic distance, \(\mathrm{disk}(x, t) = \{y \in \Z/L\Z : d(x, y) \le t\}\) (which has cardinality at most \(2(t + 1)\)), and for any subset \(A \subseteq \Z/L\Z\), let \(N_A(x, t) = \abs{A \cap \mathrm{disk}(x, t)}\). Define the maximal excess, adaptive radius, and exceptional set by
\begin{equation}\label{eq:radius-def}
\begin{gathered}
  H_A(x) = \max_{0 \le t \le L} \bigl(1024\,N_A(x, t) - t\bigr)_+,
  \qquad
  R_A(x) = 1 + \lfloor H_A(x)/64 \rfloor,\\
  B(A) = \{x \in \Z/L\Z : H_A(x) > 0\}.
\end{gathered}
\end{equation}

\begin{lemma}[Properties of the adaptive radius]\label{lem:radius}
For every \(L \ge 1\), \(A \subseteq \Z/L\Z\), and \(x, y \in \Z/L\Z\):
\begin{enumerate}
  \item \(H_A\) is \(1\)-Lipschitz (\(H_A(x) \le H_A(y) + d(x, y)\)) and \(H_A(x) \le 1024\abs{A}\), hence \(1 \le R_A(x) \le 1 + 16\abs{A}\).
  \item \(R_A(x) = 1 \implies x \notin A\), and \(8\,N_A(x, R_A(x)) \le R_A(x)\).
  \item If \(d(x, y) \le 2 R_A(x)\), then \(R_A(x) \le 3 R_A(y)\) and \(R_A(y) \le 3 R_A(x)\); moreover \(\abs{R_A(x+1) - R_A(x)} \le 1\). If \(R_A(x) \ne 1\) and \(d(x, y) \le 2 R_A(x)\), then \(y \in B(A)\).
  \item \(\abs{B(A)} \le 4096\abs{A}\).
\end{enumerate}
\end{lemma}

\begin{proof}
Since \(\mathrm{disk}(x, t) \subseteq \mathrm{disk}(y, t + d(x, y))\), we have \(N_A(x, t) \le N_A(y, t + d(x, y))\) for every \(t \ge 0\). Taking \(t\) achieving \(H_A(x)\) and comparing against \(1024 N_A(y, t + d(x, y)) \le H_A(y) + t + d(x, y)\) yields \(H_A(x) \le H_A(y) + d(x, y)\), and \(N_A(x, t) \le \abs{A}\) gives \(H_A(x) \le 1024\abs{A}\), proving~(1).

If \(x \in A\), then \(N_A(x, 0) = 1\) gives \(H_A(x) \ge 1024\) and \(R_A(x) \ge 17 > 1\). Likewise, \(1024\,N_A(x, R_A(x)) \le H_A(x) + R_A(x) \le 64 R_A(x) + R_A(x) = 65 R_A(x)\), so \(8\,N_A(x, R_A(x)) \le R_A(x)\), proving~(2). Part~(3) follows directly from the \(1\)-Lipschitz bound on \(H_A\): if \(d(x, y) \le 2 R_A(x)\), then \(H_A(y) \le H_A(x) + 2 R_A(x) \le 64 R_A(x) + 2 R_A(x)\), giving \(R_A(y) \le 3 R_A(x)\), and conversely \(H_A(x) \le H_A(y) + 2 R_A(x)\) gives \(64(R_A(x) - 1) \le 64 R_A(y) + 2 R_A(x)\), hence \(R_A(x) \le 3 R_A(y)\); if \(R_A(x) \ge 2\), then \(H_A(x) \ge 64\) and \(H_A(y) \ge H_A(x) - 2 R_A(x) > 0\), so \(y \in B(A)\).

For part~(4), every \(x \in B(A)\) admits a witness radius \(r_x \in \{0, \dots, L\}\) with \(r_x < 1024\,N_A(x, r_x)\). By greedy Vitali induction on finite sets \(S \subseteq \Z/L\Z\): pick \(x \in S\) maximizing \(r_x\), delete \(S \cap \mathrm{disk}(x, 2 r_x)\) (of cardinality at most \(2(2 r_x + 1) \le 4(r_x + 1) \le 4 \cdot 1024\,N_A(x, r_x)\)) from \(S\), and delete \(A \cap \mathrm{disk}(x, r_x)\) from \(A\). Every surviving \(y \in S \setminus \mathrm{disk}(x, 2 r_x)\) has \(d(x, y) > 2 r_x \ge r_x + r_y\), so \(\mathrm{disk}(y, r_y)\) is disjoint from \(\mathrm{disk}(x, r_x)\) and retains its witness inequality against \(A \setminus \mathrm{disk}(x, r_x)\). Induction gives \(\abs{B(A)} \le 4096\abs{A}\).
\end{proof}

Given a strip \(t = (u, v)\) and \(D \subseteq X\), write \(A_D = \{i \in \Z/L\Z : u_i \in D\}\) for the down-spin set on the main row \(u\). For any \(A \subseteq \Z/L\Z\) and \(f : \Z/L\Z \to \C\), define the weighted displacement sum
\begin{align*}
  J(A, f) &= \sum_{i \in \Z/L\Z} \sum_{n = 0}^{L - 1} J_{\mathrm{term}}(A, f; i, n),\\
  J_{\mathrm{term}}(A, f; i, n) &= \frac{\abs{f(i + n) - f(i)}^2}{R_A(i)^3}\,\1_{i \notin A,\, i + n \notin A,\, n \le 16 R_A(i)}.
\end{align*}

\begin{proposition}[Logarithm-free scale summation]\label{prop:scale-sum}
For every \(L \ge 1\), strip \(t = (u, v)\) in \(X\), and \(F : X \times 2^X \to \C\), writing \(f_D(j) = F(u_j, D)\),
\begin{equation}\label{eq:jump-sum}
  \sum_{D \subseteq X} J(A_D, f_D) \le 10^{16}\,\cB_t(F).
\end{equation}
\end{proposition}

\begin{proof}
Fix \(0 \le n < L\). We verify that the weights
\[
  W_n(i, D) = \frac{\1_{u_i \notin D,\, u_{i+n} \notin D,\, n \le 16 R_{A_D}(i)}}{R_{A_D}(i)^3},
  \qquad
  W_n'(i', D') = \frac{10^5\,\1_{n \le 512 R_{A_{D'}}(i')}}{R_{A_{D'}}(i')^3}
\]
satisfy \(\mathrm{Covers}(u, n, W_n, W_n')\). Suppose \(W_n(i, D) > 0\), \(0 \le k, l \le n\), and \(\mathrm{FixOff}(u, i+n, p)\). Set \(D_1 = \mathrm{slide}(u, i, l) D\) and \(D' = p D_1\), with corresponding row sets \(A = A_D\), \(A_1 = A_{D_1}\), and \(A' = A_{D'}\). Because \(i \notin A\) and \(l < L\), sliding shifts every site of \(A\) by at most \(1\) step (bijectively), so \(N_A(i, s) \le N_{A_1}(i, s + 1)\) and \(N_{A_1}(i, s) \le N_A(i, s + 1)\) for all \(s\), yielding \(\abs{H_A(i) - H_{A_1}(i)} \le 1\). Next, \(p\) modifies at most the single main-row site \(i + n\), so \(\abs{H_{A_1}(i) - H_{A'}(i)} \le 1024\). Finally, \(d(i, i + k) \le k \le 16 R_A(i)\) and the \(1\)-Lipschitz property of \(H_{A'}\) give
\[
  \abs{H_A(i) - H_{A'}(i + k)} \le 1 + 1024 + 16 R_A(i).
\]
Dividing by \(64\) and setting \(R = R_A(i)\) and \(R' = R_{A'}(i + k)\) yields \(R \le 32 R'\) and \(R' \le 32 R\). Hence \(n \le 16 R \le 512 R'\) and \(R^{-3} \le 32^3 (R')^{-3} \le 10^5 (R')^{-3}\), confirming \(\mathrm{Covers}(u, n, W_n, W_n')\).

Applying Proposition~\ref{prop:long-jump} for each \(0 \le n < L\) and summing over \(n\) \emph{before} bounding the \(n\)-sum at each fixed arrival node \(z' = (i', D')\) gives
\[
  \sum_{D \subseteq X} J(A_D, f_D)
  = \sum_{n=0}^{L-1} \sum_{i, D} W_n(i, D)\,\abs{F(u_{i+n}, D) - F(u_i, D)}^2
  \le \sum_{z'} G_t(z') \sum_{n=0}^{L-1} 100(n + 1)^2 W_n'(z').
\]
At any fixed \(z'\) with radius \(r = R_{A_{D'}}(i') \ge 1\), the \(n\)-sum contains at most \(513 r\) nonzero terms (those with \(n \le 512 r < 513 r\)), each bounded by \(100 (513 r)^2 \cdot 10^5 / r^3\), so the inner sum is at most
\[
  513 r \cdot 100 (513 r)^2 \cdot \frac{10^5}{r^3} = 100 \cdot 513^3 \cdot 10^5 = 1{,}350{,}056{,}970{,}000{,}000 \le 10^{16},
\]
independently of \(r\) and \(L\). Summing over \(z'\) yields~\eqref{eq:jump-sum}.
\end{proof}

\section{Tent interpolation}\label{sec:sharp}

Fix \(L \ge 2\) and a down-spin row configuration \(A \subseteq \Z/L\Z\). We say that \(A\) \emph{fits} on the row, written \(\mathrm{Fits}(A)\), if \(R_A(x) \le L\) for every \(x \in \Z/L\Z\). Throughout this section, for any \(f : \Z/L\Z \to \C\), write \(\norm{f}_2^2 = \sum_x \abs{f(x)}^2\) and \(\norm{\nabla f}_2^2 = \sum_x \abs{f(x+1) - f(x)}^2\).

\subsection{Bounded-overlap estimates}\label{subsec:tent}

For each \(x \in \Z/L\Z\), define the up-spin neighborhood, tent weights, total weight, and smoothed interpolant \(v = \mathrm{interp}_A(f)\) by
\[
  \mathrm{hood}_A(x) = \mathrm{disk}\bigl(x, 2 R_A(x)\bigr) \setminus A,
  \qquad
  a_x(j) = \1_{j \notin A}\,\bigl(R_A(x) - d(x, j)\bigr)_+,
  \qquad
  Z_x = \sum_{j \in \Z/L\Z} a_x(j),
\]
\[
  v(x) = \begin{cases}
    \dfrac{1}{Z_x}\displaystyle\sum_{j \in \Z/L\Z} a_x(j)\,f(j) & \text{if } Z_x > 0,\\[6pt]
    0 & \text{if } Z_x = 0.
  \end{cases}
\]
Notice that \(\abs{\mathrm{hood}_A(x)} \le 2(2 R_A(x) + 1) \le 6 R_A(x)\), that \(a_x(j)\) and \(a_{x+1}(j)\) both vanish for \(j \notin \mathrm{hood}_A(x)\) (since \(R_A(x+1) \le R_A(x) + 1\) and \(d(x, j) \le d(x+1, j) + 1\)), and that \(\abs{a_{x+1}(j) - a_x(j)} \le 2\) for all \(x, j\) (since both \(R_A\) and \(d(\cdot, j)\) change by at most \(1\) per step). Whenever \(R_A(x) = 1\), Lemma~\ref{lem:radius}(2) gives \(x \notin A\), so \(a_x(j) = \1_{j = x}\) and \(v(x) = f(x)\) exactly.

\begin{lemma}[Lower bound on tent mass and bounded overlap]\label{lem:tent-overlap}
Let \(A \subseteq \Z/L\Z\).
\begin{enumerate}
  \item If \(\mathrm{Fits}(A)\), then \(Z_x \ge R_A(x)^2 / 8 > 0\) for every \(x \in \Z/L\Z\).
  \item For any nonnegative functions \(a, b : \Z/L\Z \to \R_{\ge 0}\) and constant \(c \ge 0\), if \(R_A(x)\,a(x) \le c \sum_{j \in \mathrm{hood}_A(x)} b(j)\) for all \(x\), then
  \[
    \sum_{x \in \Z/L\Z} a(x) \le 42 c \sum_{j \in \Z/L\Z} b(j).
  \]
\end{enumerate}
\end{lemma}

\begin{proof}
For part~(1), let \(r = R_A(x) \le L\), let \(I = \{x + k : 0 \le k \le \lfloor r/2 \rfloor\}\), and let \(U = I \setminus A\). Since \(\lfloor r/2 \rfloor + 1 \le L\), \(\abs{I} = \lfloor r/2 \rfloor + 1\), while \(I \cap A \subseteq A \cap \mathrm{disk}(x, r)\) has cardinality at most \(r/8\) by Lemma~\ref{lem:radius}(2). Thus \(\abs{U} \ge \lfloor r/2 \rfloor + 1 - \lfloor r/8 \rfloor \ge r/4\). Every \(j \in U\) satisfies \(d(x, j) \le \lfloor r/2 \rfloor\), hence \(a_x(j) = r - d(x, j) \ge r/2\), so \(Z_x \ge \abs{U}\cdot (r/2) \ge r^2/8\).

For part~(2), summing \(a(x) \le \sum_{j \in \mathrm{hood}_A(x)} c\,b(j)/R_A(x)\) over \(x\) and interchanging the sums gives
\[
  \sum_x a(x) \le \sum_j c\,b(j) \sum_{x : j \in \mathrm{hood}_A(x)} \frac{1}{R_A(x)}.
\]
Whenever \(j \in \mathrm{hood}_A(x)\), we have \(d(x, j) \le 2 R_A(x)\), so Lemma~\ref{lem:radius}(3) gives \(R_A(j) \le 3 R_A(x)\) and \(R_A(x) \le 3 R_A(j)\), hence \(d(j, x) \le 6 R_A(j)\). Thus the inner sum runs over at most \(\abs{\mathrm{disk}(j, 6 R_A(j))} \le 2(6 R_A(j) + 1) \le 14 R_A(j)\) sites \(x\), each contributing at most \(3 / R_A(j)\). Since \(14 \cdot 3 = 42\), the bound follows.
\end{proof}

\begin{proposition}[Approximation error and gradient bound for \(v\)]\label{prop:tent-bounds}
Assume \(\mathrm{Fits}(A)\) and let \(v = \mathrm{interp}_A(f)\). Then:
\begin{enumerate}
  \item \(\norm{v - f}_2^2 \le 40{,}000 \sum_{x \in B(A)} \abs{f(x)}^2\).
  \item \(\norm{\nabla v}_2^2 \le 3 \cdot 10^{10}\,J(A, f)\).
\end{enumerate}
In particular, on any strip \(t = (u, v_{\mathrm{aux}})\) with \(f_D(j) = F(u_j, D)\),
\begin{equation}\label{eq:interp-sum}
  \sum_{D : \mathrm{Fits}(A_D)} \norm{\nabla\,\mathrm{interp}_{A_D}(f_D)}_2^2
  \le 10^{27}\,\cB_t(F).
\end{equation}
\end{proposition}

\begin{proof}
For any \(x \in \Z/L\Z\) and \(c \in \C\), \(Z_x (v(x) - c) = \sum_{j \in \mathrm{hood}_A(x)} a_x(j)(f(j) - c)\). Since \(0 \le a_x(j) \le R_A(x)\) and \(\abs{\mathrm{hood}_A(x)} \le 6 R_A(x)\), Cauchy--Schwarz and \(Z_x \ge R_A(x)^2/8\) give
\[
  \frac{R_A(x)^4}{64}\abs{v(x) - c}^2
  \le Z_x^2\abs{v(x) - c}^2
  \le 6 R_A(x) \cdot R_A(x)^2 \sum_{j \in \mathrm{hood}_A(x)} \abs{f(j) - c}^2,
\]
so dividing by \(R_A(x)^3\) yields
\begin{equation}\label{eq:mean-err}
  R_A(x)\,\abs{v(x) - c}^2 \le 384 \sum_{j \in \mathrm{hood}_A(x)} \abs{f(j) - c}^2.
\end{equation}

For part~(1), let \(b(j) = \1_{j \in B(A)}\abs{f(j)}^2\) and \(a(x) = \1_{R_A(x) \ne 1}\abs{v(x)}^2\). Whenever \(R_A(x) \ne 1\), Lemma~\ref{lem:radius}(3) implies \(\mathrm{hood}_A(x) \subseteq B(A)\) and \(x \in B(A)\), so setting \(c = 0\) in~\eqref{eq:mean-err} gives \(R_A(x) a(x) \le 384 \sum_{j \in \mathrm{hood}_A(x)} b(j)\). Applying Lemma~\ref{lem:tent-overlap}(2) gives \(\sum_x a(x) \le 42 \cdot 384 \sum_j b(j)\). Since \(v(x) = f(x)\) whenever \(R_A(x) = 1\), we have \(\abs{v(x) - f(x)}^2 \le 2(a(x) + b(x))\) at every site, so
\[
  \norm{v - f}_2^2 \le 2(42 \cdot 384 + 1)\sum_{x \in B(A)} \abs{f(x)}^2 \le 40{,}000 \sum_{x \in B(A)} \abs{f(x)}^2.
\]

For part~(2), write \(P(x) = \sum_{j, k \in \mathrm{hood}_A(x)} \abs{f(j) - f(k)}^2\). Summing~\eqref{eq:mean-err} at \(c = f(j)\) over \(j \in \mathrm{hood}_A(x)\) yields
\[
  R_A(x) \sum_{j \in \mathrm{hood}_A(x)} \abs{f(j) - v(x)}^2 \le 384\,P(x).
\]
Next, expanding \(Z_{x+1}(v(x+1) - v(x)) = \sum_{j \in \mathrm{hood}_A(x)} (a_{x+1}(j) - a_x(j))(f(j) - v(x))\) with \(\abs{a_{x+1}(j) - a_x(j)}^2 \le 4\) and \(Z_{x+1} \ge R_A(x+1)^2/8 \ge R_A(x)^2/32\) (since \(R_A(x) \le R_A(x+1) + 1 \le 2 R_A(x+1)\)), Cauchy--Schwarz gives
\[
  \frac{R_A(x)^4}{1024}\abs{v(x+1) - v(x)}^2
  \le 6 R_A(x) \cdot 4 \sum_{j \in \mathrm{hood}_A(x)} \abs{f(j) - v(x)}^2,
\]
and combining the two inequalities yields
\[
  R_A(x)^4\,\abs{v(x+1) - v(x)}^2 \le 1024 \cdot 24 \cdot 384\,P(x) = 9{,}437{,}184\,P(x).
\]
For any \(j, k \in \mathrm{hood}_A(x)\), we have \(d(j, k) \le 4 R_A(x)\) and \(R_A(x) \le 3 R_A(j) \le 9 R_A(x)\) (and symmetrically for \(k\)), so whichever of \((k - j) \bmod L\) or \((j - k) \bmod L\) attains \(d(j, k)\) is at most \(4 R_A(x) \le 12 R_A(j) \le 16 R_A(j)\) (or \(\le 16 R_A(k)\)). Hence
\[
  \abs{f(j) - f(k)}^2
  \le 27 R_A(x)^3 \Bigl(J_{\mathrm{term}}\bigl(A, f; j, (k - j) \bmod L\bigr) + J_{\mathrm{term}}\bigl(A, f; k, (j - k) \bmod L\bigr)\Bigr).
\]
Summing over \(j, k \in \mathrm{hood}_A(x)\) gives \(P(x) \le 54 R_A(x)^3 \sum_{j \in \mathrm{hood}_A(x)} \sum_{n=0}^{L-1} J_{\mathrm{term}}(A, f; j, n)\). Therefore
\[
  R_A(x)\,\abs{v(x+1) - v(x)}^2
  \le 6 \cdot 10^8 \sum_{j \in \mathrm{hood}_A(x)} \sum_{n=0}^{L-1} J_{\mathrm{term}}(A, f; j, n),
\]
since \(9{,}437{,}184 \cdot 54 = 509{,}607{,}936 \le 6 \cdot 10^8\). Applying Lemma~\ref{lem:tent-overlap}(2) gives \(\norm{\nabla v}_2^2 \le 42 \cdot 6 \cdot 10^8\,J(A, f) \le 3 \cdot 10^{10}\,J(A, f)\). Finally, summing over \(D\) with \(\mathrm{Fits}(A_D)\) and applying Proposition~\ref{prop:scale-sum} gives \(3 \cdot 10^{10} \cdot 10^{16}\,\cB_t(F) \le 10^{27}\,\cB_t(F)\).
\end{proof}

\subsection{Sharp single-row bound}\label{subsec:primitive}

To keep the exact coefficient \(1\) on all good edges \(x \notin B(A)\) when passing to the cyclic Poincar\'e inequality, we subtract the periodic primitive of the centered exceptional gradient. Identifying each \(x \in \Z/L\Z\) with its canonical representative \(\mathrm{val}(x) \in \{0, \dots, L - 1\}\), define for any \(h : \Z/L\Z \to \C\) the periodic primitive of \(h - \avg(h)\) by
\[
  q_h(x) = \sum_{k = 0}^{\mathrm{val}(x) - 1} \bigl(h(k) - \avg(h)\bigr).
\]
Because \(\sum_{k=0}^{L-1}(h(k) - \avg(h)) = 0\), \(q_h\) wraps periodically around \(\Z/L\Z\) and satisfies
\begin{equation}\label{eq:prim-step}
  q_h(x + 1) - q_h(x) = h(x) - \avg(h) \qquad (\forall x \in \Z/L\Z).
\end{equation}

\begin{lemma}[Sparse primitive bound and sparse Poincar\'e inequality]\label{lem:sparse-poincare}
Let \(L \ge 2\), let \(S \subseteq \Z/L\Z\), and let \(h : \Z/L\Z \to \C\) vanish outside \(S\).
\begin{enumerate}
  \item \(\norm{q_h}_2^2 \le 4 L \abs{S}\,\norm{h}_2^2\).
  \item For any \(a > 0\), functions \(f, u : \Z/L\Z \to \C\), and nonnegative weights \(E : \Z/L\Z \to \R_{\ge 0}\) satisfying \(\abs{u(i+1) - u(i)}^2 \le E(i)\) for all \(i \notin S\),
  \begin{equation}\label{eq:sparse-poincare}
    \wL\,\dev(f) \le (1 + a)\sum_{i \in \Z/L\Z} E(i)
    + (1 + a^{-1})\,\wL\Bigl(2\norm{f - u}_2^2 + 8 L \abs{S}\,\norm{\nabla u}_2^2\Bigr).
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
For part~(1), any subset \(I \subseteq \Z/L\Z\) obeys \(\abs{\sum_{i \in I} h(i)}^2 = \abs{\sum_{i \in I \cap S} h(i)}^2 \le \abs{S}\,\norm{h}_2^2\) by Cauchy--Schwarz. In addition, for any \(0 \le n \le L\), \(\abs{n\,\avg(h)}^2 = (n/L)^2\abs{\sum_i h(i)}^2 \le \abs{S}\,\norm{h}_2^2\). Writing \(q_h(x) = \sum_{k=0}^{\mathrm{val}(x)-1} h(k) - \mathrm{val}(x)\,\avg(h)\) gives \(\abs{q_h(x)}^2 \le 4\abs{S}\,\norm{h}_2^2\) at each \(x \in \Z/L\Z\), and summing over the \(L\) sites proves~(1).

For part~(2), set \(h(i) = \1_{i \in S}(u(i+1) - u(i))\) and \(d_0(i) = u(i+1) - u(i) - h(i)\). Then \(\avg(d_0) = -\avg(h)\) because \(\sum_i (u(i+1) - u(i)) = 0\), so by~\eqref{eq:prim-step},
\[
  (u - q_h)(i+1) - (u - q_h)(i) = d_0(i) - \avg(d_0).
\]
Applying Lemma~\ref{lem:poincare} to \(u - q_h\) and using \(\dev(d_0) \le \norm{d_0}_2^2\) yields
\[
  \wL\,\dev(u - q_h) \le \dev(d_0) \le \norm{d_0}_2^2 = \sum_{i \notin S} \abs{u(i+1) - u(i)}^2 \le \sum_{i \in \Z/L\Z} E(i),
\]
with exact coefficient \(1\). By Young's inequality \(\abs{z_1 + z_2}^2 \le (1 + a)\abs{z_1}^2 + (1 + a^{-1})\abs{z_2}^2\) applied pointwise to \((f - \avg f) = (u - q_h - \avg(u - q_h)) + (f - u + q_h - \avg(f - u + q_h))\),
\[
  \dev(f) \le (1 + a)\dev(u - q_h) + (1 + a^{-1})\norm{f - (u - q_h)}_2^2.
\]
Finally, \(\norm{f - (u - q_h)}_2^2 \le 2\norm{f - u}_2^2 + 2\norm{q_h}_2^2 \le 2\norm{f - u}_2^2 + 8 L \abs{S}\,\norm{\nabla u}_2^2\) by part~(1) and \(\norm{h}_2^2 \le \norm{\nabla u}_2^2\). Multiplying by \(\wL\) yields~\eqref{eq:sparse-poincare}.
\end{proof}

\begin{proposition}[Sharp single-row variance estimate]\label{prop:sharp-row}
Let \(L \ge 2\), \(a > 0\), let \(u : \Z/L\Z \to X\) be any row map, let \(F : X \times 2^X \to \C\), and let \(D \subseteq X\) be a configuration with \(A = \{i : u_i \in D\}\) satisfying \(\mathrm{Fits}(A)\). Writing \(f(i) = F(u_i, D)\) and \(v = \mathrm{interp}_A(f)\),
\begin{equation}\label{eq:sharp-row}
\begin{aligned}
  \wL\,\dev(f)
  &\le (1 + a)\sum_{i \in \Z/L\Z} e_F(u_i, u_{i+1}; D)\\
  &\quad + (1 + a^{-1})\,\wL\left(80{,}000\sum_{i \in B(A)} \abs{f(i)}^2 + 32{,}768\,L\,\abs{A}\,\norm{\nabla v}_2^2\right).
\end{aligned}
\end{equation}
\end{proposition}

\begin{proof}
Whenever \(x \notin B(A)\), we have \(H_A(x) = 0\), hence \(R_A(x) = 1\), and by the \(1\)-Lipschitz bound \(H_A(x+1) \le 1\), so \(R_A(x+1) = 1\) as well. By Lemma~\ref{lem:radius}(2), both \(u_x\) and \(u_{x+1}\) lie outside \(D\), so \(\tau_{u_x, u_{x+1}} D = D\), while \(v(x) = f(x)\) and \(v(x+1) = f(x+1)\). Therefore
\[
  \abs{v(x+1) - v(x)}^2 = \abs{F(u_{x+1}, D) - F(u_x, D)}^2 = e_F(u_x, u_{x+1}; D)
  \qquad (\forall x \notin B(A)).
\]
Applying Lemma~\ref{lem:sparse-poincare}(2) with \(u_{\text{there}} = v\), \(S = B(A)\), and \(E(i) = e_F(u_i, u_{i+1}; D)\), and inserting \(\norm{f - v}_2^2 \le 40{,}000\sum_{i \in B(A)} \abs{f(i)}^2\) (Proposition~\ref{prop:tent-bounds}(1)) and \(\abs{B(A)} \le 4096\abs{A}\) (Lemma~\ref{lem:radius}(4)) gives~\eqref{eq:sharp-row} (since \(2 \cdot 40{,}000 = 80{,}000\) and \(8 \cdot 4096 = 32{,}768\)).
\end{proof}

\section{Proof of the main theorems}\label{sec:assembly}

In this section we control the exceptional probability mass on \(B(A)\) and on dense rows by two-stage transport averaging, assemble the finite-volume sharp Pauli inequality, and complete the proofs of Theorems~\ref{thm:pauli} and~\ref{thm:main}.

\subsection{Exceptional-mass averaging}\label{subsec:averaging}

Fix a direction \(b \in \{0, 1\}\) and write \(\mathrm{rail}_{b,j}(i) = \mathrm{grid}_b(i, j)\) for the \(j\)-th row in frame \(b\) (so \(\mathrm{rail}_{1-b, i}(j) = \mathrm{rail}_{b, j}(i)\) are the perpendicular columns). For a single-vacancy field \(F : X \times 2^X \to \C\), define
\begin{gather*}
  M_F = \sum_{x \in X} \sum_{D \subseteq X} \abs{F(x, D)}^2,
  \qquad
  E_b(F) = \sum_{x \in X} E_F\bigl(x, x + e^{(b)}\bigr),\\
  D_b(F) = \sum_{j \in \Z/L\Z} \sum_{D \subseteq X} \dev\bigl(i \mapsto F(\mathrm{rail}_{b,j}(i), D)\bigr).
\end{gather*}
For a strip \(t_{b,j} = (\mathrm{rail}_{b,j}, \mathrm{rail}_{b, j+1})\) (when \(L \ge 2\)), applying Lemma~\ref{lem:plaquette} at every square and summing over \(j, i \in \Z/L\Z\) gives
\begin{equation}\label{eq:sum-band}
  \sum_{j \in \Z/L\Z} \cB_{t_{b,j}}(F) \le 40\bigl(E_b(F) + E_{1-b}(F)\bigr),
\end{equation}
because each parallel edge enters with coefficient \(1 + 18 + 1 + 18 = 38 \le 40\) and each perpendicular edge with coefficient \(1 + 18 + 18 = 37 \le 40\).

Given an integer scale \(1 \le r \le L\), define the scale-\(r\) marked set of a row spin configuration \(A \subseteq \Z/L\Z\) and the total exceptional probability mass by
\[
  B_r(A) = \begin{cases}
    \Z/L\Z & \text{if } \abs{A} > r,\\
    B(A) & \text{if } \abs{A} \le r,
  \end{cases}
  \qquad
  \cM_{b, r}(F) = \sum_{j \in \Z/L\Z} \sum_{D \subseteq X} \sum_{i \in B_r(A_{b, j, D})} \abs{F(\mathrm{rail}_{b, j}(i), D)}^2,
\]
where \(A_{b, j, D} = \{i \in \Z/L\Z : \mathrm{rail}_{b, j}(i) \in D\}\). Clearly \(A \subseteq A' \implies B_r(A) \subseteq B_r(A')\).

We bound \(\cM_{b, r}(F)\) by a general transport-averaging lemma along any injective line \(u : \Z/L\Z \to X\). Write \(E_u(F) = \sum_i E_F(u_i, u_{i+1})\) and \(M_u(F) = \sum_{i, D} \abs{F(u_i, D)}^2\). For \(k \in \Nat\), let \(W_{u, k}(i, D) = (i + k, \mathrm{slide}(u, i, k) D)\) be the bijection on \((\Z/L\Z) \times 2^X\) representing actual \(k\)-step hole transport along \(u\). For any nonnegative weight \(p : (\Z/L\Z) \times 2^X \to \Nat\), write \(\mathrm{portion}_u(F, p) = \sum_{z} p(z)\abs{F(u_{z_1}, z_2)}^2\).

\begin{lemma}[Transport averaging along a line]\label{lem:portion-bound}
Let \(u : \Z/L\Z \to X\) be injective, \(B, r \in \Nat\), and let \(p, q : (\Z/L\Z) \times 2^X \to \Nat\) and \(v_0, \dots, v_{r-1} : (\Z/L\Z) \times 2^X \to \Nat\) satisfy:
\begin{enumerate}
  \item \(p(z) \le B\) for every \(z\);
  \item \(p(z) \le v_n(W_{u, n} z)\) whenever \(0 \le n < r\) and \(F(u_{z_1}, z_2) \ne 0\);
  \item \(\sum_{n = 0}^{r - 1} v_n(z) \le q(z)\) whenever \(F(u_{z_1}, z_2) \ne 0\).
\end{enumerate}
Then
\begin{equation}\label{eq:portion-bound}
  r\,\mathrm{portion}_u(F, p)
  \le 2\Bigl(B r^3 E_u(F) + \mathrm{portion}_u(F, q)\Bigr).
\end{equation}
\end{lemma}

\begin{proof}
At any \(0 \le n < r\), bijectivity of \(W_{u, k}\) and Cauchy--Schwarz over the \(n\) steps give
\[
  \sum_{z} \abs{F(u_{(W_{u, n} z)_1}, (W_{u, n} z)_2) - F(u_{z_1}, z_2)}^2 \le n^2 E_u(F).
\]
Using \(\abs{F(u_{z_1}, z_2)}^2 \le 2\abs{F(u_{(W_{u, n} z)_1}, (W_{u, n} z)_2) - F(u_{z_1}, z_2)}^2 + 2\abs{F(u_{(W_{u, n} z)_1}, (W_{u, n} z)_2)}^2\), multiplying by \(p(z)\), applying \(p(z) \le B\) to the difference term and \(p(z) \le v_n(W_{u, n} z)\) to the arrival term (when \(F(u_{z_1}, z_2) \ne 0\)), and reindexing the arrival sum by the bijection \(W_{u, n}\) yields
\[
  \mathrm{portion}_u(F, p)
  \le 2\bigl(B n^2 E_u(F) + \mathrm{portion}_u(F, v_n)\bigr)
  \le 2\bigl(B r^2 E_u(F) + \mathrm{portion}_u(F, v_n)\bigr).
\]
Summing over \(n = 0, \dots, r - 1\) and applying assumption~(3) produces~\eqref{eq:portion-bound}.
\end{proof}

\begin{proposition}[Two-stage exceptional-mass bound]\label{prop:exceptional-mass}
Let \(1 \le r \le L\), \(m \in \Nat\), and \(b \in \{0, 1\}\). Suppose \(F : X \times 2^X \to \C\) vanishes whenever \(x \in D\) or \(\abs{D} \ne m\). Then
\begin{equation}\label{eq:exceptional-mass}
  \cM_{b, r}(F)
  \le 32{,}768\left(r^2\bigl(E_b(F) + E_{1-b}(F)\bigr) + \frac{m}{r^2}\,M_F\right).
\end{equation}
\end{proposition}

\begin{proof}
\emph{Stage 1 (horizontal along rows).} Fix a row \(u = \mathrm{rail}_{b, j}\) and define \(p(i, D) = \1_{i \in B_r(A_D)}\) (so \(B = 1\)). For any \(A \subseteq \Z/L\Z\), define the widened set \(\widetilde A = A \cup (A + 1)\), which has \(\abs{\widetilde A} \le 2\abs{A}\). When \(F(u_i, D) \ne 0\), we have \(u_i \notin D\), i.e., \(i \notin A_D\). For any \(0 \le n < r \le L\), sliding rightward by \(n\) steps moves each down spin of \(A_D\) by \(0\) or \(-1\) modulo \(L\), so \(A_D \subseteq \widetilde{A_{D'}}\) where \((i', D') = W_{u, n}(i, D)\) has \(i' - n = i\). By monotonicity of \(B_r\),
\[
  p(i, D) \le v_n(i', D') := \1_{i' - n \in B_r(\widetilde{A_{D'}})}
  \qquad (F(u_i, D) \ne 0).
\]
At any fixed arrival configuration \((i', D')\), the map \(n \mapsto i' - n\) is injective on \(\{0, \dots, r - 1\}\), so the number of \(n < r\) with \(i' - n \in B_r(\widetilde{A_{D'}})\) is at most both \(r\) and \(\abs{B_r(\widetilde{A_{D'}})}\). If \(\abs{\widetilde{A_{D'}}} \le r\), Lemma~\ref{lem:radius}(4) gives \(\abs{B_r(\widetilde{A_{D'}})} \le 4096\abs{\widetilde{A_{D'}}} \le 8192\abs{A_{D'}}\); if \(\abs{\widetilde{A_{D'}}} > r\), then \(2\abs{A_{D'}} > r\), so \(r \le 8192\abs{A_{D'}}\). In either case,
\[
  \sum_{n = 0}^{r - 1} v_n(i', D') \le 8192\,\min\bigl(r, \abs{A_{D'}}\bigr).
\]
Applying Lemma~\ref{lem:portion-bound} to each row \(u = \mathrm{rail}_{b, j}\) and summing over \(j \in \Z/L\Z\) gives
\begin{equation}\label{eq:stage1}
  r\,\cM_{b, r}(F)
  \le 2\Bigl(r^3 E_b(F) + 8192\,\mathcal T\Bigr),
  \qquad
  \mathcal T = \sum_{j, i, D} \min\bigl(r, \abs{A_{b, j, D}}\bigr)\,\abs{F(\mathrm{rail}_{b, j}(i), D)}^2.
\end{equation}

\emph{Stage 2 (vertical along columns).} Rewriting \(\mathcal T\) by columns \(u' = \mathrm{rail}_{1-b, i}\) gives \(\mathcal T = \sum_i \mathrm{portion}_{u'}(F, p_{\mathrm{col}})\) with \(p_{\mathrm{col}}(j, D) = \min(r, \abs{A_{b, j, D}}) \le r\) (so \(B = r\)). Whenever \(F(u'_j, D) \ne 0\), we have \(u'_j = \mathrm{rail}_{b, j}(i) \notin D\), so the vertical slide \(\mathrm{slide}(u', j, n)\) modifies at most the single site \(\mathrm{rail}_{b, j}(i)\) on row \(j\) and leaves every existing down spin of row \(j\) untouched:
\[
  A_{b, j, D} \subseteq A_{b, j, D'}
  \qquad \text{for } (j', D') = W_{u', n}(j, D).
\]
Setting \(v'_n(j', D') = \abs{A_{b, j' - n, D'}}\), we have \(p_{\mathrm{col}}(j, D) \le v'_n(W_{u', n}(j, D))\). At any arrival \((j', D')\) with \(F(u'_{j'}, D') \ne 0\), the hypothesis gives \(\abs{D'} = m\), and because \(n \mapsto j' - n\) is injective on \(\{0, \dots, r - 1\}\),
\[
  \sum_{n = 0}^{r - 1} v'_n(j', D')
  = \sum_{n = 0}^{r - 1} \abs{A_{b, j' - n, D'}}
  \le \sum_{s \in \Z/L\Z} \abs{A_{b, s, D'}} = \abs{D'} = m.
\]
Applying Lemma~\ref{lem:portion-bound} to each column \(u' = \mathrm{rail}_{1-b, i}\) and summing over \(i \in \Z/L\Z\) gives
\begin{equation}\label{eq:stage2}
  r\,\mathcal T \le 2\bigl(r^4 E_{1-b}(F) + m\,M_F\bigr).
\end{equation}
Multiplying~\eqref{eq:stage1} by \(r\) and inserting~\eqref{eq:stage2} gives
\[
  r^2\,\cM_{b, r}(F)
  \le 2 r^4 E_b(F) + 32{,}768\bigl(r^4 E_{1-b}(F) + m\,M_F\bigr)
  \le 32{,}768\bigl(r^4(E_b(F) + E_{1-b}(F)) + m\,M_F\bigr).
\]
Dividing by \(r^2 > 0\) establishes~\eqref{eq:exceptional-mass}.
\end{proof}

\subsection{Sharp Pauli bound and spin drop}\label{subsec:final-proofs}

\begin{proposition}[Quantitative finite-volume Pauli bound]\label{prop:quant-pauli}
Let \(T, L, m \in \Nat\) satisfy \(32 \le T \le L\), let \(a > 0\), and set
\[
  \eta(L, T, m) = \frac{10^{40}}{T} + 4 \cdot 10^{10}\,T^2\,\frac{m}{L^2}.
\]
Then every \(g \in \mathcal W(X)\) satisfying \(\mathrm{Physical}(g)\) and \(\mathrm{Weight}_m(g)\) obeys
\begin{equation}\label{eq:quant-pauli}
  \wL\,\norm{g}^2
  \le (1 + a)\,\kin(g)
  + (1 + a^{-1})\,\eta(L, T, m)\bigl(4\,\wL\,\norm{g}^2 + 2\,\kin(g)\bigr).
\end{equation}
\end{proposition}

\begin{proof}
Set \(r = \lfloor L / T \rfloor\). Since \(32 \le T \le L\), we have \(r \ge 1\), \(1 + 16 r \le 32 r \le r T \le L\), and \(L \le 2 r T\) (as \(L = r T + (L \bmod T) < (r + 1) T \le 2 r T\)). In particular, by Lemma~\ref{lem:poincare} (\(\wL L^2 \le 64\)) and \(r \le L\),
\begin{equation}\label{eq:lengths-bounds}
\begin{gathered}
  \wL(r^2 + L r) \le \frac{2 \wL L^2}{T} \le \frac{128}{T},
  \qquad
  10^{10}\frac{m}{r^2} \le 4 \cdot 10^{10}\,T^2\frac{m}{L^2} \le \eta(L, T, m),\\
  10^{36}\wL(r^2 + L r) \le \frac{128 \cdot 10^{36}}{T} \le \eta(L, T, m).
\end{gathered}
\end{equation}

Fix \(b \in \{0, 1\}\) and any field \(F : X \times 2^X \to \C\) vanishing whenever \(x \in D\) or \(\abs{D} \ne m\). On each row \(u = \mathrm{rail}_{b, j}\) and configuration \(D\) with \(A = A_{b, j, D}\):
\begin{itemize}
  \item If \(\abs{A} > r\), then \(B_r(A) = \Z/L\Z\), so \(\dev(f) \le \norm{f}_2^2 = \sum_{i \in B_r(A)} \abs{f(i)}^2\), and multiplying by \(\wL \le (1 + a^{-1})\wL\) immediately dominates \(\wL\dev(f)\) by \(80{,}000(1 + a^{-1})\wL\sum_{i \in B_r(A)}\abs{f(i)}^2\).
  \item If \(\abs{A} \le r\), then \(R_A(x) \le 1 + 16\abs{A} \le 1 + 16 r \le L\) for all \(x\), so \(\mathrm{Fits}(A)\) holds, \(B_r(A) = B(A)\), and Proposition~\ref{prop:sharp-row} applies with \(\abs{A} \le r\).
\end{itemize}
In both cases, defining \(S(j, D) = \norm{\nabla\,\mathrm{interp}_{A_{b, j, D}}(f_{j, D})}_2^2\) if \(\mathrm{Fits}(A_{b, j, D})\) and \(S(j, D) = 0\) otherwise,
\begin{align*}
  \wL\,\dev(f_{j, D})
  &\le (1 + a)\sum_i e_F(u_i, u_{i+1}; D)\\
  &\quad + (1 + a^{-1})\wL\left(80{,}000\sum_{i \in B_r(A)} \abs{f_{j, D}(i)}^2 + 32{,}768\,L\,r\,S(j, D)\right).
\end{align*}
Summing over \(j\) and \(D\), combining Proposition~\ref{prop:tent-bounds}~\eqref{eq:interp-sum} with~\eqref{eq:sum-band} to bound \(\sum_{j, D} S(j, D) \le 4 \cdot 10^{28}(E_b(F) + E_{1-b}(F))\), and inserting Proposition~\ref{prop:exceptional-mass} gives
\[
  \wL\,D_b(F)
  \le (1 + a) E_b(F)
  + (1 + a^{-1})\wL\left(10^{10}\frac{m}{r^2} M_F + 10^{36}(r^2 + L r)\bigl(E_b(F) + E_{1-b}(F)\bigr)\right),
\]
using \(80{,}000 \cdot 32{,}768 \le 10^{10}\) and \(32{,}768 \cdot 4 \cdot 10^{28} \le 10^{36}\). Applying~\eqref{eq:lengths-bounds} simplifies this to
\[
  \wL\,D_b(F)
  \le (1 + a) E_b(F)
  + (1 + a^{-1})\,\eta(L, T, m)\bigl(\wL M_F + E_b(F) + E_{1-b}(F)\bigr).
\]

Now substitute \(F_y(x, D) = g(x, y, D)\) and sum over \(y \in X\). Since \(\mathrm{Physical}(g)\) and \(\mathrm{Weight}_m(g)\) hold, each \(F_y\) vanishes whenever \(x \in D\) or \(\abs{D} \ne m\); moreover \(\sum_y M_{F_y} = \norm{g}^2\), \(\sum_y D_b(F_y) = V_b(g)\), and \(\sum_y E_b(F_y) = \norm{(T_{e^{(b)}} - 1) g}^2\). Adding the resulting estimates for \(b = 0, 1\) and for both \(g\) and \(\mathrm{turn}\,g\) (which is also physical of weight \(m\) and has the same norm), and invoking Lemma~\ref{lem:two-row} gives~\eqref{eq:quant-pauli}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:pauli}]
Given \(\varepsilon > 0\), set \(a = \varepsilon / 2 > 0\). Choose an integer \(T \ge 32\) satisfying
\[
  12(1 + a^{-1})\cdot 10^{40} \le a T,
\]
and define
\begin{equation}\label{eq:cutoff-def}
  \delta = \delta(a, T) := \frac{a}{48 \cdot 10^{10}(1 + a^{-1}) T^2} > 0,
  \qquad
  L_0 = T.
\end{equation}
Let \(L \ge L_0\), \(m \le \delta L^2\), and let \(g \in \mathcal W(X)\) satisfy \(\mathrm{Physical}(g)\) and \(\mathrm{Weight}_m(g)\). The two conditions on \(T\) and \(m\) ensure \(6(1 + a^{-1})\eta(L, T, m) \le a\). If \(\kin(g) \ge \wL\norm{g}^2\), the desired bound \((1 - \varepsilon)\wL\norm{g}^2 \le \kin(g)\) holds trivially. Otherwise \(\kin(g) \le \wL\norm{g}^2\), so Proposition~\ref{prop:quant-pauli} yields
\[
  \wL\,\norm{g}^2
  \le \kin(g) + a\,\wL\,\norm{g}^2 + \frac{a}{6}\bigl(4\,\wL\,\norm{g}^2 + 2\,\wL\,\norm{g}^2\bigr)
  = \kin(g) + 2 a\,\wL\,\norm{g}^2,
\]
and hence \((1 - \varepsilon)\wL\,\norm{g}^2 = (1 - 2a)\wL\,\norm{g}^2 \le \kin(g)\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Specialize the proof of Theorem~\ref{thm:pauli} to \(a = 1/512\) and \(T = 10^{50}\). Then \(T \ge 32\),
\[
  12(1 + 512)\cdot 10^{40} = 6{,}156 \cdot 10^{40} \le \frac{1}{512}\cdot 10^{50},
\]
and in~\eqref{eq:cutoff-def},
\[
  \delta\bigl(\tfrac{1}{512}, 10^{50}\bigr)
  = \frac{1}{512 \cdot 48 \cdot 10^{10} \cdot 513 \cdot 10^{100}}
  = \frac{1}{12{,}607{,}488 \cdot 10^{110}}
  \ge 10^{-120}.
\]
Consequently, for every integer \(L \ge 10^{50}\), every \(m \le 10^{-120} L^2\), and every physical \(g\) with \(\mathrm{Weight}_m(g)\),
\begin{equation}\label{eq:explicit-pauli}
  \left(1 - \frac{1}{256}\right)\wL\,\norm{g}^2 \le \kin(g).
\end{equation}

Let \(L \ge 10^{50}\) (so \(L \ge 4\)). We verify clauses (b), (a), and (c) of the explicit part first.
\begin{itemize}
  \item \emph{Fixed down-spin eigenstates.} Let \(g \ne 0\) be physical with \(H g = E_0(L) g\) and \(\mathrm{Weight}_m(g)\). If \(m \le 10^{-120} L^2\), then~\eqref{eq:explicit-pauli}, the Dirichlet identity~\eqref{eq:dirichlet}, and Theorem~\ref{thm:energy} would give
  \[
    \left(1 - \frac{1}{256}\right)\wL\,\norm{g}^2
    \le \kin(g)
    = \bigl(E_0(L) + 8\bigr)\norm{g}^2
    \le \left(1 - \frac{1}{128}\right)\wL\,\norm{g}^2,
  \]
  contradicting \(\wL\norm{g}^2 > 0\). Hence \(m > 10^{-120} L^2\).
  \item \emph{Definite-spin eigenstates.} Let \(g \ne 0\) be physical with \(H g = E_0(L) g\) and \(\mathrm{Spin}_S(g)\) for some \(S \in \R\). If \(S \ge 0\), Proposition~\ref{prop:hw} produces a nonzero physical ground eigenstate \(f\) with \(H f = E_0(L) f\), \(\mathrm{Weight}_m(f)\), and \(\Smax(L) - S = m\), so \(\Smax(L) - S = m > 10^{-120} L^2\). If instead \(S < 0\), then \(L \ge 4\) directly yields \(\Smax(L) - S > (L^2 - 2)/2 \ge L^2/4 \ge 10^{-120} L^2\). This establishes clause~(b).
  \item \emph{Ground spin sectors.} Suppose \(S \in \R\) satisfies \(E(L; S) = E_0(L)\). By Theorem~\ref{thm:energy} and \(\wL \le 4\), \(E_0(L) \le -8 + (1 - 1/128)\wL < 0\). Because \(\inf \varnothing = 0\), the sector \(\mathcal U_S(X)\) must be nonempty. Proposition~\ref{prop:spectrum}(3) then supplies a normalized eigenstate \(g \in \mathcal U_S(X)\) with \(H g = E(L; S) g = E_0(L) g\), and clause~(b) yields \(\Smax(L) - S \ge 10^{-120} L^2\), proving clause~(a).
  \item \emph{Electron representation.} For any site ordering \(\rho\) and any nonzero \(F\) with \(\mathrm{Electron}(F)\), \(H_\rho^{\mathrm{el}} F = E_0(L) F\), and \(\mathrm{Spin}_S(F)\), Proposition~\ref{prop:gauge}(2) implies that \(g = \mathcal U_\rho F\) is nonzero, physical, and satisfies \(H g = E_0(L) g\) and \(\mathrm{Spin}_S(g)\), so clause~(b) gives \(\Smax(L) - S \ge 10^{-120} L^2\), proving clause~(c).
\end{itemize}
Finally, setting \(c = 10^{-120}\), \(c_1 = 1/8\), \(c_2 = 64\), and \(L_0 = 10^{50}\) combines Theorem~\ref{thm:energy}, Proposition~\ref{prop:spectrum}(3), and clause~(a) to prove parts~(1)--(3) of Theorem~\ref{thm:main} for all even \(L \ge L_0\).
\end{proof}

\section{Discussion}\label{sec:discussion}

Theorem~\ref{thm:main} resolves a longstanding conceptual puzzle about the breakdown of Nagaoka ferromagnetism upon adding a second hole on the two-dimensional square torus. Because the energy difference between the ground state and the fully polarized ferromagnet is only \(E_F - E_0 = \Theta(L^{-2})\), the energy \emph{density} advantage vanishes as \(\Theta(L^{-4})\) in the thermodynamic limit, matching the asymptotic degeneracy noted by Fang et al.~\cite{Fang1989}, Trugman~\cite{Trugman1990}, and Tian~\cite{Tian1991JPA}. Nevertheless, our sharp finite-volume Pauli exclusion bound (Theorem~\ref{thm:pauli}) shows that this vanishing energy gain cannot be realized by any sub-macroscopic number of spin flips: even though only two electrons are missing from the entire \(L \times L\) lattice, \emph{every} ground multiplet must flip at least a positive fraction \(c L^2\) of the spins.

The physical contrast with the one-hole Nagaoka theorem is instructive. For a single hole, the lowest kinetic energy \(-4\) is achieved in the spatially constant \(k = 0\) mode with all spins aligned, so spin textures can only raise the energy. With two holes, fermionic antisymmetry excludes placing both holes in \(k = 0\), forcing an \(O(L^{-2})\) kinetic energy penalty \(\wL = 4\sin^2(\pi/L)\) in the ferromagnetic sector. A dilute cloud of \(m = o(L^2)\) reversed spins leaves enough clean paths across the torus that two-row plaquette detours effectively restore the background spin configuration along arbitrary hole displacements, so fermionic antisymmetry still enforces asymptotically the full penalty \((1 - \varepsilon)\wL\). To relieve this kinetic frustration by a fixed fraction of \(\wL\), the spin background must distort macroscopically across the entire volume, as exemplified by the planar spiral state \(\Psi\) and its orthogonal correction \(\Phi\).

Several natural theoretical questions remain open beyond the scope of our proof:
\begin{enumerate}
  \item \emph{Exact ground-state spin and singletness.} Early diagonalizations resolved energies by total spin~\cite{Takahashi1982} and found that the ground-state spin varies nonmonotonically with hole number~\cite{Riera1989}. For two holes, Fang et al.~\cite{Fang1989} found singlet ground states on small periodic clusters. Kusakabe and Aoki~\cite{Kusakabe1994} identified spiral correlations on the scale of the system. Theorem~\ref{thm:main} bounds the spin deficit in every ground multiplet but leaves open the limiting spin density and whether \(E(L;0)=E_0(L)\) for even \(L\).
  \item \emph{Sharp constants and threshold size.} Our witnesses \(c = 10^{-120}\) and \(L_0 = 10^{50}\) arise from elementary, non-optimized combinatorial bounds in the Vitali covering, tent gradient, and two-stage transport averaging. Sharpening these inequalities to physically realistic lattice sizes would require tighter control of the overlap constants and displacement scales.
  \item \emph{Other boundary conditions, hole counts, and positive hole density.} The second hole occupies an open shell at \(k=(\pm 2\pi/L,0)\) or \((0,\pm 2\pi/L)\) in the fully polarized state. On a \(4\times4\) torus with two holes at \(U=\infty\), Kusakabe and Aoki~\cite{Kusakabe1995} found a singlet at zero flux and full polarization at half a flux quantum. Barbieri et al.~\cite{Barbieri1990} analyzed stability against a single spin flip as the hole number varies. Shell filling strongly affects the magnetization of finite clusters~\cite{Liang1995,Becca2001}. At fixed positive hole density, Shastry et al.~\cite{Shastry1990} proved a spin-flip instability for sufficiently large doping. It remains to determine when a volume-scale spin deficit persists under a boundary twist, for other fillings, or in higher dimensions.
  \item \emph{Interplay with finite repulsion \(U < \infty\).} For hopping magnitude \(t\), the strong-coupling expansion gives antiferromagnetic superexchange \(J = 4t^2/U\) to leading order~\cite{MacDonald1988}. In the Hubbard model at large finite \(U\), Yun et al.~\cite{Yun2023} found ferromagnetic domains around the two holes in singlet states on small periodic clusters. In the two-dimensional \(t\)--\(J\) model, White and Affleck~\cite{White2001} studied the one-hole ferromagnetic polaron, and Eisenberg et al.~\cite{Eisenberg2002} found evidence for phase separation at low hole density. Determining how the size of the ferromagnetic regions for two holes scales with \(L\) and \(U/t\) as both grow remains open.
\end{enumerate}

\appendix
\section{Formal verification in Lean 4}\label{app:verification}

The standalone Lean~4.36.0~\cite{Lean4} formalization \code{nagaoka-two-holes-lean} (Lean commit \code{611c117bfaf7b7ae}, Mathlib~v4.36.0~\cite{Mathlib} commit \code{fc4f59e577feb1a4}, Apache-2.0 license) proves all ten target theorems from first principles using only Lean's three standard axioms \code{propext}, \code{Classical.choice}, and \code{Quot.sound}, with zero \code{sorry} in any proof module and no floating-point arithmetic, numerical diagonalization, or external theorem assumed. The repository is publicly available at \url{https://github.com/takkyu2/nagaoka-two-holes-lean} and archived on Zenodo at \url{https://doi.org/10.5281/zenodo.25562090}.

\subsection{Declaration concordance}\label{subsec:concordance}

The independent specification file \code{Challenge.lean} (264 physical lines, 11,283 bytes) imports six targeted \code{Mathlib} submodules, defines all 44 model constants in the \code{Nagaoka} namespace, and states ten target theorems. The proof entry point \code{Solution.lean} (138 lines) imports no part of \code{Challenge.lean}; it proves all ten targets across 50 implementation modules under \code{Nagaoka/} (5,088 lines total), built on an independent copy of the 44 model definitions in \code{Model.lean}, \code{Hopping.lean}, \code{Electrons.lean}, \code{SpinModel.lean}, and \code{Casimir.lean}. Across the repository there are 54 Lean files, each starting with a \code{module} header, with the longest file at 264 physical lines.

Table~\ref{tab:concordance} maps all ten comparator-verified targets in \code{Challenge.lean} and \code{Solution.lean} to the corresponding statements in this paper. Minor notational adaptations were made for mathematical readability: \code{Site L}, \code{mass g}, \code{pair f g}, \code{energy g}, \code{kinetic g}, \code{ES L S}, \code{ordered}, \code{raise}, \code{lower}, \code{casimir}, and \code{sMax L} are written \(X\), \(\norm{g}^2\), \(\ip{f}{g}_{\R}\), \(E(g)\), \(\kin(g)\), \(E(L; S)\), \(\mathcal U_\rho\), \(S^+\), \(S^-\), \(S^2\), and \(\Smax(L)\), respectively.

\begin{table}[htbp]
\centering\footnotesize
\caption{Concordance between the ten Lean~4.36.0 targets in \code{Challenge.lean} / \code{Solution.lean} (namespace \code{Nagaoka}) and the numbered statements in this paper.}
\label{tab:concordance}
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}p{3.8cm}>{\raggedright\arraybackslash}X@{}}
\toprule
Manuscript statement & Lean target (\code{Nagaoka.*}) & Primary implementation modules\\
\midrule
Lemma~\ref{lem:zero-mode} & \code{zero_mode} & \code{Model}, \code{Zero}\\
Proposition~\ref{prop:gauge}(1)--(2) & \code{microscopic_model} & \code{Electrons}, \code{SpinModel}, \code{Fermion}, \code{Bridge}\\
Proposition~\ref{prop:spectrum} & \code{finite_spectrum} & \code{Forms}, \code{Transport}, \code{Dirichlet}, \code{Compact}, \code{Variational}, \code{Highest}\\
Proposition~\ref{prop:hw} & \code{highest_weight} & \code{Ladder}, \code{Casimir}, \code{Symmetry}, \code{Highest}\\
Proposition~\ref{prop:spiral} & \code{spiral_correction} & \code{Character}, \code{Poincare}, \code{Rows}, \code{Saturation}, \code{Spiral}, \code{SpiralMean}, \code{Residual}, \code{Gain}\\
Theorem~\ref{thm:energy} & \code{energy_window} & \code{Saturation}, \code{Gain}\\
Proposition~\ref{prop:gauge}(3) & \code{electron_spectrum} & \code{Fermion}, \code{Variational}, \code{Bridge}, \code{ElectronGround}\\
Theorem~\ref{thm:pauli} & \code{sharp_pauli} & \code{Squares}--\code{Scale}, \code{Tent}--\code{Sharp}, \code{Average}--\code{Dilute}\\
Theorem~\ref{thm:main}(a)--(c) & \code{all_ground_spins} & \code{Bridge}, \code{Dilute}, \code{Drop}, \code{ElectronGround}\\
Theorem~\ref{thm:main}(1)--(3) & \code{macroscopic_spin_drop} & \code{Gain}, \code{Highest}, \code{Drop}, \code{Solution}\\
\bottomrule
\end{tabularx}
\end{table}

\subsection{Local verification}\label{subsec:verif-record}

A clean isolated build (\texttt{scripts/verify.sh -\/-nanoda} on arm64 macOS, 820.210~s combined step time, peak single-process RSS 3.04~GiB) verified all 51 solution modules with zero warnings, checked the three permitted axioms on both \code{Axioms.lean} and an independently restated copy of \code{Challenge.lean} in a fresh namespace, audited all 1,035 local kernel declarations (864 theorems and 159 definitions) and compared all 44 model definitions body-for-body across separate Lake environments via \code{scripts/Interface.lean}. Dual-kernel comparison via \code{lake comparator} (\code{scripts/compare.sh}) and direct replays of the immutable \code{Solution.ndjson} export confirmed acceptance of all ten targets (29,481 exported declarations) by both Lean's default kernel and the independent external checker \code{con-ron} (\texttt{-\/-jobs=2 -\/-verified}); a separate advisory check with \code{nanoda} (31,066 declarations) also passed with zero errors. The SHA-256 digest of the 54 Lean source files is
\[
  \text{\small\code{d7ac001f979c065ede6ec0b29f3c510dbc74349f484d996f476cafb0f105a971}},
\]
and the SHA-256 digest of all 65 verification inputs is
\[
  \text{\small\code{93dfe79efd01e21d862644cc2e59da06c56f49cb3d24edf1a7a4e0465e3a5614}}.
\]

\par\medskip\noindent\emph{Scope of verification.}\enspace
The record above reflects local self-assessment rather than hosted registry execution or independent peer review. While the ten theorems in \code{Challenge.lean} / \code{Solution.lean} are machine-checked by Lean and \code{con-ron}, the prose exposition in Sections~\ref{sec:intro}--\ref{sec:discussion} has no separate machine certification independent of the Lean proof terms.

\end{document}